\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage{enumitem}
\usepackage[hidelinks,breaklinks=true,hypertexnames=false]{hyperref}
\usepackage{xurl}
\usepackage{accsupp}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\D}{\mathcal D}

\newcommand{\G}{\mathcal G}
\newcommand{\HH}{\mathcal H}
\newcommand{\Id}{\mathrm{id}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\co}{conv}

\newcommand{\copyeq}[2]{\BeginAccSupp{method=escape,ActualText={\detokenize{#1}}}#2\EndAccSupp{}}
\setlist{itemsep=2pt,topsep=4pt}
\makeatletter
\renewcommand*{\l@section}{\@dottedtocline{1}{0pt}{2.2em}}
\makeatother
\title{A Counterexample to Gardner's\\
Measurable Equidecomposition Conjecture}
\author{Akihiro Koide\\[2pt]\small
\href{https://orcid.org/0009-0002-8391-3480}{ORCID: 0009-0002-8391-3480}}
\date{}
\hypersetup{pdftitle={A Counterexample to Gardner's Measurable Equidecomposition Conjecture},pdfauthor={Akihiro Koide}}
\begin{document}
\maketitle

\begin{abstract}
Gardner asked whether bounded measurable sets equidecomposable under
an amenable group of isometries always admit a measurable
equidecomposition, allowing a new finite list of isometries.
We construct counterexamples in every Euclidean dimension using
compact nowhere dense sets of positive measure. On the line five
translations suffice for a counterexample, whereas an equidecomposition
by at most four isometries always admits a measurable replacement.
For initial translations whose differences span a prescribed
$d$-dimensional space the sharp number is $d+4$. The examples
attaining it exclude all measurable replacements by invertible
affine maps, even modulo null sets.
A second construction in dimensions at least two uses five isometries
and excludes all finite lists of real analytic diffeomorphisms, even
up to null sets, although one volume-preserving smooth diffeomorphism
suffices. For this pair, measurable equidecomposition
in a Denjoy--Carleman class with derivative bounds $CA^j M_j$ and
log-convex $M_j/j!$ is equivalent to nonquasianalyticity.
For translations we also prove a cancellation law distinguishing
odd from even multiplicities.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

For subsets $A,B$ of $\R^p$, a finite list of maps gives an
\emph{equidecomposition} if some bijection $A\to B$ agrees at each
point with a member of the list. Equivalently, a finite partition of
$A$ is carried piece by piece onto a partition of $B$. Count the
distinct maps used, including the identity if used. Pieces using the
same map can be joined. No regularity of the pieces is implicit.
A \emph{measurable} equidecomposition requires Lebesgue measurable
pieces. Unless stated otherwise the bijection is on all points.
For a measurable equidecomposition \emph{modulo null sets} we may
delete measurable null sets on both sides. All competing maps of the
Euclidean sets are global diffeomorphisms of the ambient space.
Both they and their inverses preserve null sets. By volume preservation
we mean preservation of Lebesgue measure, allowing either orientation.

\subsection{The question and the results}
Suppose that two bounded Lebesgue measurable sets are equidecomposable
under an amenable group of Euclidean isometries. Must there be a
measurable equidecomposition by isometries? This is Gardner's
conjecture \cite{Gardner}, in the formulation of
\cite[p.~2754]{CS}, \cite[Conjecture~1]{Kun} and
\cite[Conjecture~1.1]{Uniform}. The new maps may be chosen after
both sets are known. Their number can be arbitrarily large and they
may lie outside the original group. The answer is negative even for
compact subsets of the line.

Two counts are involved. We minimize the number of maps in the
\emph{initial} equidecomposition, where pieces may be arbitrary.
To prove an obstruction we must rule out \emph{every} finite list
in the replacement class, with no bound on its size. In a positive
replacement result we require only that the new list be finite.

\begin{theorem}[The line]\label{thm:line}
There are compact nowhere dense subsets of $\R$ of equal positive
length equidecomposable by five translations but admitting no
measurable equidecomposition by invertible affine maps, even modulo
null sets. Five is the least possible number of initial isometries
in a counterexample to Gardner's conjecture on the line, allowing
arbitrary bounded measurable sets and both signs of the isometries.
\end{theorem}

The count in higher dimensions depends on how many directions
the initial translations use. For a finite nonempty set $S$ of
translation vectors let $E(S)=\operatorname{span}_{\R}(S-S)$.
Using differences makes the count invariant under translating one
of the sets before the comparison.

\begin{theorem}[Translation lists]\label{thm:directions}
For each $\copyeq{1 <= d <= p}{1\le d\le p}$ and each $d$-dimensional linear subspace
$\copyeq{E subseteq R^p}{E\subseteq\R^p}$, the least size of an initial translation list
$S$ with $\copyeq{E(S)=E}{E(S)=E}$ in a counterexample is $d+4$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For bounded measurable sets, $\copyeq{|S| <= dim E(S)+3}{|S|\le \dim E(S)+3}$ implies the
existence of a measurable equidecomposition by finitely many
translations whenever an equidecomposition by $S$ exists.
\item There are compact nowhere dense sets of equal positive volume
attaining $d+4$ which admit no measurable equidecomposition, even
modulo null sets, by invertible affine maps. Every translation list
$S'$ equidecomposing these particular sets satisfies $\copyeq{E(S') supseteq E}{E(S')\supseteq E}$.
\item With $d+12$ initial translations one can exclude even finite
measurable replacements by real analytic diffeomorphisms modulo
null sets, again with compact nowhere dense sets of equal positive
volume.
\end{enumerate}
\end{theorem}

In particular, the unrestricted minimum for initial translations
is five in every dimension. A singleton list itself works measurably.
Part (iii) gives an upper bound of thirteen for the stronger analytic
obstruction on the line. The
following different construction gives a sharper contrast in
higher dimensions.

\begin{theorem}[Analytic and smooth maps]\label{thm:regular}
In every $\R^p$, $p\ge2$, there are compact nowhere dense sets of
equal positive volume with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The identity, a reflection and three rotations in a common
plane give an equidecomposition. Their group is virtually abelian.
For this pair five maps are necessary even with arbitrary pieces
and real analytic diffeomorphisms.
\item No finite list of real analytic diffeomorphisms gives a
measurable equidecomposition, even modulo null sets.
\item A single volume-preserving $C^\infty$ diffeomorphism takes
one set onto the other.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:dc} locates the change in (ii)--(iii) at the
Denjoy--Carleman quasianalyticity criterion. In Gevrey classes the
minimum number of measurable moves can drop from five to one at
any prescribed order greater than one, with either value at that
order (Theorem~\ref{thm:gevrey}). The minimality in
Theorem~\ref{thm:regular}(i) concerns the constructed pair.
We leave open the universal minimum for initial isometries in
dimensions above one.

\subsection{Relation to measurable matching}
The distinction between fixing and changing the group can be seen
already for intervals. Following Laczkovich's matching obstruction
\cite{Lacz}, Kun \cite[Theorem~2]{Kun} gave two intervals that can
be matched using four isometries, with no measurable matching even
in the group they generate. A single translation outside that group
matches the intervals. More generally the positive results of
Cie\'sla and Sabok \cite[Theorem~2 and Corollary~3]{CS} and
Bowen, Kun and Sabok \cite[Theorem~1.4]{Uniform} concern sets
satisfying additional uniformity hypotheses for a group action.
For instance, the uniformity of \cite[Definition~1.2]{Uniform}
requires a positive lower bound on the proportion of the set in
each sufficiently invariant finite orbit segment. To see the obstruction
to applying this hypothesis, reduce a compact nowhere dense set modulo
a full lattice. Its image is still nowhere dense, since locally the
image is covered by finitely many closed nowhere dense translates.
For a free action by translations on the torus, every fixed finite
pattern, in particular any given F{\o}lner set, misses this image on
a nonempty open set of starting points. A null modification can affect
only a null set of starting points for that pattern.
Our examples place the obstruction in many mutually separated regions
so that every finite list of new maps fails in at least one of them.

There are two independent constructions. The first gives a short
route to a negative answer in the plane. The second works on the
line and attains the sharp translation bound. The arguments for
minimality are different.
\begin{itemize}
\item Sections~\ref{sec:circle}--\ref{sec:fourlower} prove
Theorem~\ref{thm:regular}. The interval obstruction is an integer
crossing count forced by symmetry to be a half-integer. The main
geometric step forces unrestricted analytic maps back into a
dihedral action on a positive-measure family of slices. Flat
perturbations can evade this step. Section~\ref{sec:gevrey}
quantifies how much perturbation is needed.
\item Sections~\ref{sec:transfer}--\ref{sec:fourline} prove the
positive implications behind the two minimality statements. We
use measurable matching results of Bowen, Kun and Sabok \cite{BKS}.
When the integer rank of the translation differences exceeds their
real dimension by two, the two ends of a path can obstruct a
measurable choice. Enlarging the list by suitable translations
removes this obstruction.
\item Sections~\ref{sec:digits}--\ref{sec:compression} construct the
translation examples. On the line a reflection cannot be simulated
by a translation on a positive-measure interval. We use successive
digits instead, encoding paths by their vertices and edges. Sparse
relations between the digit weights restrict the extra translations
that can act on a layer. Gaps in the digit sets and a simultaneous
choice of layer positions exclude the remaining maps. Two columns
of auxiliary copies reduce the resulting long list of translations
to the asserted size. This proves Theorems~\ref{thm:line}
and~\ref{thm:directions}.
\end{itemize}

The auxiliary copies also lead to a general cancellation law
(Sections~\ref{sec:odd}--\ref{sec:classes}). In a fixed translation
group any even multiplicity suffices to make an arbitrary
equidecomposition measurable. An odd multiplicity works only if
one copy works. We prove this by a sharp distance-three matching
criterion. The same construction on the line produces continuum
many independent obstructions on a single compact set, all killed
by adjoining an arbitrarily short interval.

\section{Two intervals and a conserved integer}\label{sec:circle}

The starting point for Theorem~\ref{thm:regular} is Kun's pair of
intervals \cite[Theorem~2]{Kun}. We will need
both the closed endpoints and an obstruction stable under adding
common copies. A copy is a separate labelled sheet. Maps between sheets
act on the interval coordinate and may change the label freely.

\begin{lemma}\label{lem:mirror}
Let $0<a<l$, $I=[0,l]$, $J=[a,a+l]$. Suppose $a/l$ is irrational.
An all-point equidecomposition from $I$ to $J$ exists with the four maps
\begin{equation}\label{eq:four}
 \copyeq{t, t+2a, 2a-t, 2l-t}{t,\qquad t+2a,\qquad 2a-t,\qquad 2l-t.}
\end{equation}
For any integer $b\ge0$, no measurable equidecomposition, even modulo
null sets, takes $b+1$ copies of $I$ to $b$ copies of $I$ and one
copy of $J$ by finitely many maps from
\begin{equation}\label{eq:dihedral}
 \copyeq{D(a,l) = { t -> +/-t + 2pa + 2ql : p,q in Z }}{
 \D(a,l)=\{t\mapsto\pm t+2pa+2ql:p,q\in\Z\}.}
\end{equation}
For rational $a/l=p/q$ in lowest terms, an all-point solution by
the four maps with pieces that are finite unions of intervals and
singletons exists when $q$ is odd. When $q$ is even the four maps
give such a solution from $[0,l)$ to $[a,a+l)$, but even all the
maps of \eqref{eq:dihedral} cannot match the closed intervals at
all points, with or without the common copies.
\end{lemma}

\begin{proof}
On the circle of length $2l$ consider $r(t)=-t$ and $s(t)=2a-t$.
The arcs $I$ and $J$ are transversals for $r$ and $s$, respectively.
Join the points in each two-point orbit of either involution. For an
irrational ratio, a cycle would give a period of $sr$, rotation through
$2a$. The four fixed points $0,l,a,a+l$ lie in distinct components,
since an orbit consists of points $\pm t+2ka$ modulo $2l$.
Take alternate vertices on each ray starting with its endpoint, and
choose either parity on each double ray. This gives a common transversal.

For a reduced ratio $p/q$ with $q$ odd, components without fixed points
are even cycles. A rotation orbit containing a fixed point is invariant
under both involutions. Each acts on its indices by $i\mapsto k-i$
modulo $q$ and fixes exactly one index. The fixed points are distinct.
The resulting path on $q$ vertices has a parity containing both endpoints.
Choose that parity, and on cycles take the parity containing the least
representative in $[0,2l)$. These choices use finitely many comparisons
of piecewise affine functions with finitely many breakpoints.

For even $q$ the orbit of zero is $\{2jl/q:0\le j<q\}$.
It contains both $r$-fixed points and neither $s$-fixed point
since $p$ is odd. It meets $I$ in $q/2+1$ points and $J$ in $q/2$.
The intervals lie in $[0,2l)$, so these counts apply on the line
to the orbit of zero under \eqref{eq:dihedral} as well. The discrepancy
survives adding equal numbers of copies of $I$.

In fact deleting just the right endpoint on each side suffices.
The orbit of zero and its translate by $a$ form two disjoint paths,
each on $q$ vertices, with endpoints $0,l$ and $a,a+l$, respectively.
Choose the parity containing $0$ on the first and that containing $a$
on the second. This omits $l$ and $a+l$, respectively. On all other
orbits use the cycle rule above. The chosen set now meets once
every $r$-orbit except $\{l\}$ and every $s$-orbit except $\{a+l\}$.

Pass from the source interval to the chosen set by $r$-orbits
and from there to the target interval by $s$-orbits, using the
half-open convention in the even case. The first step fixes $0$.
For $t>0$ the reflected point is represented by $2l-t$. The possible
second-step reflected positions are $2a-t$ and $2a+t$ modulo $2l$. If $2a-t<0$ then $2a-t+2l>a+l$, and if $2a+t\ge2l$ then
$2a+t-2l<a$. Thus \eqref{eq:four} suffices including the endpoints.

Now suppose $a/l$ is irrational and assume a measurable solution
modulo null sets with $b$ common sheets. Put $R(t)=t+2a$ on the
circle and $j=1_J$.
Superimpose the sheets and add the reflection by $r$ of each transport.
For a move $t\mapsto-t+2pa$ interchange the two destinations in this
pair, sending $t$ to $R^{-p}t$ and $-t$ to $R^p(-t)$. This swaps the reflected pair of targets without changing their
multiplicity. Each resulting move runs along rotation edges and is
accompanied by its reflection, which traverses the reflected edges
in reverse orientation. The source multiplicity is $b+1$, the target
multiplicity $b+j(t)+j(-t)$, and $j(-t)=1-j(Rt)$ almost everywhere.

Let $V(t)$ count net crossings of $t\to Rt$, with reverse crossings
negative. This is a bounded measurable integer function since only
finitely many exponents and sheets occur. A move of exponent $p>0$
on a set $U$, for instance, contributes $\sum_{i=0}^{p-1}1_U(R^{-i}t)$.
The reflected edge runs from $-t$ to $-t-2a$. Subtracting incoming
from outgoing crossings and using the multiplicities therefore gives
\begin{equation}\label{eq:flux}
 \copyeq{V(-t-2a) = -V(t), V(t)-V(t-2a) = j(t+2a)-j(t)}{
 V(-t-2a)=-V(t),\qquad V(t)-V(t-2a)=j(Rt)-j(t).}
\end{equation}
Hence $V-j\circ R$ is invariant under the irrational rotation.
Its nonconstant Fourier coefficients vanish, so $V(t)=c+j(Rt)$
almost everywhere for a constant integer $c$. Substitute this
expression in the first identity of \eqref{eq:flux}. The left side
is $c+j(-t)=c+1-j(Rt)$ and the right side is $-c-j(Rt)$.
This forces $2c=-1$, a contradiction.
\end{proof}

The translation by $a$ alone takes $I$ to $J$. Our task is to force
\eqref{eq:dihedral} on some positive-measure family of slices even when
the competing transformations are chosen after the sets are fixed.

\section{Routing the four interval maps with three rotations}\label{sec:torus}

Angles are in turns. Write $e(t)=(\cos 2\pi t,\sin 2\pi t)$,
$\T=\R/\Z$ and $\|t\|_{\T}=\dist(t,\Z)$. We shall route the three
nonidentity maps of \eqref{eq:four} through copies of an interval.
An integer vector records the number of steps in each of three
rotations. We need two independent windings
\begin{equation}\label{eq:winding}
 \copyeq{v = (1,1,1), w = (1,2,1), Lambda = Zv+Zw}{
 v=(1,1,1),\qquad w=(1,2,1),\qquad \Lambda=\Z v+\Z w.}
\end{equation}
A third coordinate lets us recognize which windings a competing map
can simulate. The graphs below live in a three-dimensional parameter torus.
Their integer lifts index angles in a single physical plane. A vertex of a discretized graph will
index a small angular sector. Arrivals at the same vertex with windings
$v$ and $w$ will give the two displacements $2a$ and $2l$, respectively.

\subsection{A family of polygonal graphs}
For every positive integer $m$ choose $B_m,C_m\in(0,1/10)^3$.
Suppress $m$ and use the following lifted paths, each with two private
intermediate vertices and three straight edges. The last two columns
specify a dominant coordinate of the first and last edge.
\begin{center}
\begin{tabular}{ccccc}
\toprule
Path & Start & Finish & First & Last\\
\midrule
$T$ & $B$ & $B+v$ & 1 & 1\\
$D$ & $-B$ & $B+v$ & 1 & 2\\
$E$ & $-B$ & $B+w$ & 2 & 3\\
\bottomrule
\end{tabular}
\end{center}
All coordinates increase along every edge. A dominant increment
exceeds twenty times each of the other two. These are open conditions,
feasible by taking the dominant increments near $1/5$ and the smaller
ones near $1/250$. Take all $24$ free real coordinates per index
(the two vectors $B,C$ and the six intermediate vertices), across
all indices, algebraically independent over $\Q$. This can be done
one coordinate at a time in open boxes. Pass to $\T^3$ and identify
equal roots. Add the isolated vertex $C$ to each graph. Its sole purpose
is to force a map with identity linear part in Section~\ref{sec:fourlower}.

\begin{lemma}\label{lem:geometry}
The graphs in $\T^3$ are embedded and pairwise disjoint. In one graph
the only pairs with sum zero are the two opposite roots. A common
value of $Y-\sigma X$, with $X,Y$ in the same graph and
$\sigma\in\{1,-1\}$, realized in four different graphs is zero.
If in each of three different graphs one takes the plane through the
origin spanned by any two distinct edge directions, the three planes
intersect only at zero.
\end{lemma}

\begin{proof}
In the coefficient space of the eight free vectors put the roots at
$\pm e_0$, the six interior vertices at $e_1,\dots,e_6$, and the isolated
one at $e_7$, using the standard basis here only. The coefficient vector
along an edge is the linear interpolation of its endpoints. It determines
the graph point uniquely, is never zero, and has its negative in the graph
only at a root. Indeed a nonroot has a positive nonroot coordinate,
and the support and signs on an open edge determine that edge. Each lift
also has an additive term affine in its parameter with integer coefficients.

An unintended coincidence or opposite pair allows one free vector
with nonzero coefficient to be solved for using the other coordinates,
two edge parameters and an integer lift. Over $\Q$ this bounds the
transcendence degree by $24-3+2<24$, or by $48-3+2<48$ across graphs.
If a common value is nonzero, solve for one vector in each of the four
graphs. The remaining coordinates, eight parameters and a lift of the
common value give at most $96-12+8+3=95$ generators.

Two distinct edges have linearly independent formal difference vectors,
by inspection of their private endpoints. Their actual directions
can thus be assigned arbitrary values when testing a polynomial identity
in the free vectors. The determinant whose rows are the three cross
products is not identically zero, since the rows can be prescribed to be
the three coordinate vectors. Algebraic independence gives the last claim.
\end{proof}

\subsection{Integer paths and rational angles}
For a large even integer $N$ put
\begin{equation}\label{eq:qgrid}
 \copyeq{q_i = iN+1 (i=1,2,3), Q = diag(q_1,q_2,q_3), L = q_1 q_2 q_3}{
 q_i=iN+1\ (i=1,2,3),\qquad Q=\operatorname{diag}(q_1,q_2,q_3),
 \qquad L=q_1q_2q_3.}
\end{equation}
The $q_i$ are pairwise coprime, since a common divisor divides the
difference of the indices and is odd. Multiply the lifted paths by $Q$.
Round $QB_m$ to $b_m$ and correct every occurrence of a root accordingly,
retaining the shifts $Qv,Qw$. Round $QC_m$ as well. Follow each corrected
edge by increasing one integer coordinate at each half-integer crossing,
breaking ties in coordinate order. All steps are positive coordinate steps.
The two roots, the internal path positions and the isolated vertex
are the \emph{slots}. Terminal positions stand for the positive root.
For every slot $z$ there is a lift $X_z$ on its original graph with
\begin{equation}\label{eq:round}
 \copyeq{max norm of Q^(-1)z - X_z <= 1/N}{
 \|Q^{-1}z-X_z\|_\infty\le 1/N.}
\end{equation}
The two errors from moving an endpoint and rounding are each at most
half a lattice unit in each coordinate.

\begin{lemma}\label{lem:slots}
For any fixed finite set of indices, for all sufficiently large even $N$
the slots are distinct modulo $Q\Z^3$, including across indices. The
last steps on $T,D,E$ have coordinates $1,2,3$, respectively.
\end{lemma}

\begin{proof}
A collision along a sequence would, after taking limits in
\eqref{eq:round}, give the same graph point by Lemma~\ref{lem:geometry}.
At an isolated vertex there is only one slot. At any nonroot on a path
the two lifts converge to the same lift. Congruence becomes equality,
excluded by strict increase of the sum of coordinates.
At a root subtract the corresponding terminal shifts. Offsets are
$o(N)$, nonnegative on departure and nonpositive on arrival. Nonzero
offsets along distinct departures from that root, or distinct arrivals,
have different largest coordinates. Indeed after scaling and endpoint
correction the dominant increment still exceeds five times the others.
If a smaller coordinate rounds in absolute value to $k\ge1$, the
dominant one before rounding exceeds $5(k-1/2)>k+1/2$.
This also proves the last-step assertion by reading backwards.
\end{proof}

At stage $n\ge2$ use the first $n$ graphs, one per layer. We choose
one vector of angles $\alpha$ for all stages by nested closed boxes
with interior in $(0,1)^3$. Inside the preceding box take a rational
point $(a_i/d_i)_{i=1}^3$ with positive coordinates. Take $N$ an even
multiple of all its numerators and denominators, large enough for
Lemma~\ref{lem:slots}, increasing strictly with $n$. Then
$p_i=iN a_i/d_i$ is an integer coprime to $q_i$ and $p_i/q_i$ can be
made as close to $a_i/d_i$ as desired. The grid angles
$c_z=\sum_i z_i p_i/q_i\bmod1$ are distinct, by multiplying a congruence
by $L$ and reducing modulo each $q_i$. They are distinct even modulo
a half turn since $L$ is odd.

After the slots and these rational angles have been fixed we shall
choose a positive $\rho<1/(1000L)$. Every point $\alpha$ of the new
box will satisfy
\begin{equation}\label{eq:delta}
 \copyeq{0 < delta_i = q_i alpha_i - p_i < rho, 2a = v dot delta, 2l = w dot delta}{
 0<\delta_i=q_i\alpha_i-p_i<\rho,\qquad
 2a=v\cdot\delta,\qquad 2l=w\cdot\delta.}
\end{equation}
We may require $l\in(\rho/3,2\rho/3)$ and put $a/l$ in any given
open subinterval of $(1/2,1)$. For example at $l=\rho/2$, $a/l=u$,
take $\delta_2=2l(1-u)$ and $\delta_1=\delta_3=l(2u-1)$, then vary
in an open neighbourhood. Take $\rho$ small enough to stay in the old box.
Avoid the first $n$ rational hyperplanes in a fixed enumeration and
take the diameter below $2^{-n}$. Thus $1,\alpha_1,\alpha_2,\alpha_3$
are rationally independent. In particular $a/l$ is irrational at every
stage. All of $a,l,\delta,N,Q,L$ may depend on the stage. Since
$|z_i|\le3q_i$, the true centre angles
$\theta_z=z\cdot\alpha\bmod1$ are within $9\rho$ of $c_z$ and have
pairwise distances at least $1/(2L)$ throughout that stage.

\subsection{A rigidity statement for four layers}
This is where we pass from approximate agreement of angles to exact
membership in the group of Lemma~\ref{lem:mirror}.

\begin{lemma}\label{lem:fourlayers}
Fix $M$, a sign $\sigma$, and $\tau\in\T$. In the first $M$ layers of
stage $n$ consider within-layer pairs of slots with
$\|\tau-(z'-\sigma z)\cdot\alpha\|_{\T}\le \gamma_n$, where
$\gamma_n=o(1/L)$ and $\rho=o(1/L)$. If such pairs occur in at least
four layers at arbitrarily late stages, there is a unique $b\in\Z^3$
with $\tau=b\cdot\alpha\bmod1$. At every sufficiently late stage with
at least four such layers, \emph{every} such pair satisfies
\begin{equation}\label{eq:rigid}
 \copyeq{z' - sigma z = b + Qh, h in Lambda, norm_inf(h) <= 7, tau - (z' - sigma z) dot alpha = -h dot delta mod 1}{
 \begin{aligned}
 z'-\sigma z&=b+Qh,\qquad h\in\Lambda,\quad \|h\|_\infty\le7,\\
 \tau-(z'-\sigma z)\cdot\alpha&\equiv-h\cdot\delta\pmod1 .
 \end{aligned}}
\end{equation}
\end{lemma}

\begin{proof}
All differences $d=z'-\sigma z$ in question have the same residue
modulo $Q\Z^3$. Indeed their grid angles are within
$\gamma_n+18\rho=o(1/L)$ of $\tau$. Write $d=b_n+Qh$ using the
centred representative, so $x_n=Q^{-1}b_n\in[-1/2,1/2]^3$
and $\|h\|_\infty\le7$.

Follow any sequence of qualifying stages. Mark one pair arbitrarily
and choose three others from distinct further layers. Pass to a
subsequence fixing the four indices, their edges or vertices, and the
four vectors $h$. Take limits of $x_n$ and of all edge parameters.
For the two lifts $X,Y$ in each pair,
\[
 \copyeq{Y - sigma X = h + x_n + O(1/N)}{
 Y-\sigma X=h+x_n+O(1/N).}
\]
The common torus value must be zero by Lemma~\ref{lem:geometry},
so $x_n\to0$. The two limit points coincide for the plus sign and
are opposite roots for the minus sign. Their lifted difference or
sum belongs to $\Lambda$, giving $h\in\Lambda$ in each case.

Subtract the limiting lifts. Each change is parallel to its fixed
edge, or zero for a vertex. Thus $x_n$ is within $O(1/N)$ of a
fixed plane from each graph, adding a second direction if needed.
The normals of the first three planes are independent. Inverting
this fixed matrix gives $x_n=O(1/N)$, so $b_n$ stays bounded.
On a further subsequence $b_n=b$ is constant and
$\tau=b\cdot\alpha\bmod1$ by taking limits. Independence gives
uniqueness. Substitution gives \eqref{eq:rigid} for the marked pair.
Marking a violating pair along any purported infinite sequence of
failures proves the uniform assertion.
\end{proof}

\section{Layers in Euclidean space}\label{sec:layers}

We do the construction in $\R^p$ for each $p\ge2$. It is important
that a competing map need not preserve the original plane. In place
of taking a product with a box, we give different layers different
transverse directions. Denote projection onto the first two coordinates
by $\Pi$ and onto the last $p-2$ by $\Pi^\perp$. Set
\begin{equation}\label{eq:unit}
 \copyeq{u(t,y)=(e(t),y)/sqrt(1+|y|^2), y in R^(p-2)}{
 u(t,y)=\frac{(e(t),y)}{\sqrt{1+|y|^2}},\qquad y\in\R^{p-2}.}
\end{equation}
In the plane the $y$ variable is absent. In each stage choose the
rational grid of Section~\ref{sec:torus} first.

\subsection{Directions sampled one per layer}
Write $D(p,k)=\binom{p+k-1}{k}$. We may choose $|y_m|<1/4$, one
per layer, and a number $0<\xi_n\le1$ so that for $1\le k\le n$
and any homogeneous polynomial $P$ of degree $k$ with maximum absolute
coefficient one, at most $D(p,k)-1$ layers have \emph{some} slot with
\begin{equation}\label{eq:unisolvent}
 \copyeq{|P(u(c_z,y_m))| < xi_n}{|P(u(c_z,y_m))|<\xi_n.}
\end{equation}
Indeed, select $D(p,k)$ different layers and one slot from each,
whenever possible. In the monomial evaluation determinant omit the
normalizing factor on each row. Group columns by the monomial
$y^\beta$. Assign to each group $k-|\beta|+1$ distinct rows, exhausting
the rows. In the determinant as a polynomial in the independent $y_m$,
the coefficient of the resulting product is, up to sign, the product
of binary homogeneous evaluation determinants of degrees $k-|\beta|$.
These are nonzero since the grid angles are distinct modulo a half
turn. This also proves the assertion for $p=2$. Avoid finitely many
polynomial zero sets and take $\xi_n$ below the reciprocals of the
maximum row-sum norms of all these inverse matrices. Vacuous constraints
may be ignored.

\subsection{Choosing sets of radii before choosing the errors}
Put $r_0=r_0(n)$ and take
\begin{equation}\label{eq:radii}
 \copyeq{R_m = r_0 L^(-(m-1)), I_m=[R_m,R_m+R_m^(n+1)], r_0 < min(L^(-n), 2^(-n) xi_n^2)}{
 R_m=r_0 L^{-(m-1)},\qquad I_m=[R_m,R_m+R_m^{n+1}],\qquad
 r_0<\min\{L^{-n},2^{-n}\xi_n^2\}.}
\end{equation}
Take $N\ge100$ and $r_0<1/100$ below the square of the preceding
stage's smallest $R_m$, if any. Consecutive radii in the whole sequence
then have ratio tending to zero. We shall retain a finite disjoint
union $K_m$ of positive-length compact nowhere dense sets in $I_m$,
called blocks. Here and below positive length means positive
one-dimensional Lebesgue measure.

\begin{lemma}\label{lem:radial}
Let $K$ be the union of the sets of radii retained at earlier stages.
Write $S$ for the largest number of slots in a layer of this stage.
There is a finite $D_n>n+1$ fixed before shrinking $r_0$ such that,
for all sufficiently small $r_0$, the following can be arranged.
Blocks in the same layer are at distance at least $r_0^{D_n}$ from
one another. For any family of at most $nS$ real functions on $I_m$
satisfying
\[
 \copyeq{xi_n |r-r'|/(100n) <= |f(r)-f(r')| <= n |r-r'|}{
 \frac{\xi_n}{100n}|r-r'|\le |f(r)-f(r')|\le n|r-r'|,}
\]
there is a whole block in $K_m$ whose image under each function is
at distance at least $r_0^{D_n}$ from $K$.
\end{lemma}

\begin{proof}
Use translated and scaled copies of the following compact subset of
$[0,1]$. Delete from the middle of each dyadic interval of length
$2^{-j}$, $j\ge0$, an open interval of length $4^{-j}/16$.
The total length removed is at most $1/8$. Every subinterval of $[0,1]$ contains
a dyadic interval of at least an eighth of its length. Consequently
every interval of length $x\le1$ contains a gap from $K$ of length
at least $c_K x^2$ with $c_K>0$. For a finite union of separated
copies, cut the interval at the endpoints of their containing intervals
and use a longest remaining subinterval. We always take these containing
intervals disjoint. If $K$ is empty the avoidance is automatic.

On the central half of a working interval of length $x$ the image
under one function contains an interval of length at least
$\xi_n x/(200n)$. Pull back the closed middle half of a gap there.
Both the length retained and its image distance from $K$ are bounded
below by a positive constant times $x^2$. The constant depends only
on the earlier stages and the present grid and directions. Iterating
at most $nS$ times from $I_m$ gives uniform lower bounds by a constant
times $r_0^{(n+1)2^{nS}}$. Partition $I_m$ in advance at a mesh between
one twentieth and one tenth of a common such bound. Place one copy
of the compact set in the central half of each cell. At least one cell
lies in the surviving interval, regardless of the choice of functions.
Increasing the exponent absorbs all fixed constants.
\end{proof}

We may now shrink $r_0$ further, construct $K_m$ as above, and choose
$\rho$ so that, along the construction,
\begin{equation}\label{eq:separation}
 \copyeq{rho < min_m R_m^n, n rho / r_0^(D_n) -> 0}{
 \rho<\min_m R_m^n,\qquad n\rho/r_0^{D_n}\longrightarrow0.}
\end{equation}
Choose the errors and the next angle box as in \eqref{eq:delta}.
In particular $\rho=o(1/L)$. In Sections~\ref{sec:fourlower}
and~\ref{sec:gevrey} we will also impose a tolerance determined by
the finite list of slots. It is fixed before $r_0$, independently
of $\rho$ and of any competing maps.

\subsection{The sets and the all-point bijection}
In slot $z$ of layer $m$ take the points
\begin{equation}\label{eq:sectors}
 \copyeq{x=r u(theta_z + t,y), r in K_m, |y-y_m| <= rho}{
 x=r\,u(\theta_z+t,y),\qquad r\in K_m,\quad |y-y_m|\le\rho,}
\end{equation}
with intervals of local angles as follows.
\begin{center}
\begin{tabular}{lcc}
\toprule
Slot & Source $A$ & Target $B$\\
\midrule
Positive root $b_m$ & $I$ & $J$\\
Negative root $-b_m$ & $-I$ & $-I$\\
Interior of $T$ and isolated vertex & $I$ & $I$\\
Interior of $D$ or $E$ & $-I$ & $-I$\\
\bottomrule
\end{tabular}
\end{center}
Thus in each layer the two sets differ only at the positive root.
Take the union over all layers and add the origin to each set. Slots
are disjoint by the angular separation, and layers are separated
radially. The only possible new limit point across stages is the origin.
The sets are compact, have empty interior, and have equal positive volume.
Indeed the volume element is
\begin{equation}\label{eq:element}
 \copyeq{dx=2 pi r^(p-1) (1+|y|^2)^(-p/2) dr dt dy}{
 \dd x=2\pi r^{p-1}(1+|y|^2)^{-p/2}\dd r\,\dd t\,\dd y,}
\end{equation}
as follows by first using $(v'e(t),v'y)$ and then putting
$v'=r/\sqrt{1+|y|^2}$. It is independent of the slot and local angle.

Act in the first plane, leaving the remaining coordinates fixed. The
moves are the identity, the reflection $e(t)\mapsto e(-t)$ and the
three rotations through $\alpha_i$. Fix $r,y$ and use the first part
of Lemma~\ref{lem:mirror}. For $t$ at the positive root, stay there
in the identity case. For $t+2a$ use path $T$ at local angle $t$.
For $2a-t$ or $2l-t$ first reflect to the negative root with local
angle $-t$, then use $D$ or $E$ at that angle. Along each selected
route send every point simultaneously to the next point. Thus a point
moves only one step. The accumulated rotation on $T$ is $2a$ modulo
one, while on $D,E$ it is the root separation $2b_m\cdot\alpha$ plus
$2a,2l$, respectively. To verify the simultaneous assignment, first keep the positive
source root and positive target root as separate copies. For two
different $t$ the internal points of their routes are disjoint.
On each path the local coordinate is injective in $t$, and the only
possible shared slot between distinct paths is the negative root,
where the coordinate is $-t$ on both. Each used internal point
receives and sends one point. The final positive coordinates run
through $J$ exactly once by the interval bijection. Leave unused
common points and the origin fixed. The routing includes $t=0$ since the two roots are
distinct. The rotation subgroup is abelian of index two.

\section{Rigidity at the accumulating point}\label{sec:contact}

A contact of $g$ is an equality $g(x)=x'$ with $x,x'\in A\cup B$.
We test a finite family of global $C^\infty$ diffeomorphisms together
with their inverses. We say a smooth function is flat at a point if
all derivatives there, including the value, vanish.

\begin{lemma}\label{lem:select}
Given this family, there is a fixed $M$ such that at every sufficiently
late stage one of the first $M$ layers has a block with the following
property. Every contact starting at a radius in the block stays in that
layer and has
\begin{equation}\label{eq:contact}
 \copyeq{g(x)=W_g x+F_g(x), W_g=diag(U_g,Id), U_g e(t)=e(sigma_g t + b_g dot alpha), F_g flat at 0}{
 \begin{aligned}
 g(x)&=W_gx+F_g(x),\qquad W_g=\operatorname{diag}(U_g,\Id),\\
 U_ge(t)&=e(\sigma_g t+b_g\cdot\alpha),\qquad F_g\ \text{flat at }0 ,
 \end{aligned}}
\end{equation}
where the sign and the integer vector are fixed by $g$. The slots satisfy
\eqref{eq:rigid} for these data. If either slot is isolated, both are
isolated and $W_g=\Id$.
\end{lemma}

\begin{proof}
The order of the quantifiers matters. For each fixed map the
number of exceptional layers is bounded independently of $M$.
For instance, if $k_g$ is the order of the first nonzero term
of $x\mapsto g(x)-Dg(0)x$ beyond the linear part for a map fixing zero, we
can budget $D(p,k_g)-1$ extra omissions for that map. Set this
extra allowance to zero when there is no such term or $g(0)\ne0$.
In addition allow $2(p-1)+D(p,2)-1+3$ omissions per map for the
tests below. Choose $M$ greater than the sum over maps and inverses,
then take $n$ sufficiently large depending on the family and $M$.

\smallskip\noindent
\emph{Maps moving the origin.}
For $g(0)\ne0$ the radial derivative of $|g(ru)|$ at $r=0$ is the nonzero
linear form $u\mapsto \langle Dg(0)u,g(0)\rangle/|g(0)|$. Omit at most
$p-1$ layers by \eqref{eq:unisolvent}. At all slots of the remaining layers its
absolute value at $u(c_z,y_m)$ is at least $c_g\xi_n$ for a fixed $c_g>0$.
On all of $I_m$ the derivatives in the directions
$u(\theta_z,y_m)$ differ from these values by $O_g(\rho+r_0)=o(\xi_n)$.
Thus the functions $r\mapsto|g(ru(\theta_z,y_m))|$ obey the two bounds
of Lemma~\ref{lem:radial}. At large $n$ there are at most $nS$ functions
in a layer for all such maps combined. Choose one block simultaneously
for them. Allowing the variation of $y,t$ in \eqref{eq:sectors}
changes these values by $O_g(r\rho)=o(r_0^{D_n})$. Hence no earlier
stage is reached. The image stays bounded away from zero, excluding
all other contacts.

\smallskip\noindent
\emph{Linear parts at the origin.}
For $g(0)=0$ we have $|g(x)|\asymp_g|x|$ near zero. The separation of
the radii allows only contacts within a layer. Put $W=Dg(0)$ and
$u_z=u(c_z,y_m)$. Dividing the contact equation by $r$ gives
\begin{equation}\label{eq:firstjet}
 \copyeq{W u_z = u_(z') + O_g(R_m+R_m^n+rho)}{
 W u_z=u_{z'}+O_g(R_m+R_m^n+\rho).}
\end{equation}
The transverse components of $u_z,u_{z'}$ are equal, as are the lengths
of their first two components. A nonzero row of $\Pi^\perp(W-\Id)$
therefore allows contacts in at most $p-1$ layers. Likewise, if the
quadratic polynomial $|\Pi W x|^2-|\Pi x|^2$ is nonzero, at most
$D(p,2)-1$ layers allow contacts. In each case use
\eqref{eq:unisolvent} since the error in \eqref{eq:firstjet} is
$o_g(\xi_n)$. Omit those layers. If both tests vanish identically,
$\Pi W$ kills the transverse space and is orthogonal on the first plane.
This proves the required block form, with $Ue(t)=e(\sigma t+\tau)$.

The planar component of a unit direction used here has length bounded
below by $1/2$. Thus \eqref{eq:firstjet} implies the angular test of
Lemma~\ref{lem:fourlayers} with $\gamma_n=C_g(r_0+\rho)=o(1/L)$.
Count the layers satisfying the test among the first $M$ before
any omissions. If there are fewer than four, omit these at most
three. Otherwise \eqref{eq:rigid} holds for all the contacts at
sufficiently late such stages. In particular the vector $b_g$, when
needed, is independent of the stage.

\smallskip\noindent
\emph{Higher derivatives.}
After \eqref{eq:rigid} the difference of the transformed centre angles
is at most $21\rho$ modulo one. The transverse parameters differ by
at most $2\rho$. Consequently at a contact
\begin{equation}\label{eq:thin}
 \copyeq{|g(x)-Wx| <= C_p r (rho+R_m^n)}{
 |g(x)-Wx|\le C_p r(\rho+R_m^n).}
\end{equation}
If $g-W$ is not flat, take a nonzero component of its first nonvanishing
homogeneous term, of degree $k\ge2$. Omit at most $D(p,k)-1$ layers
using \eqref{eq:unisolvent} for $n\ge k$. Passing to actual directions
costs $O_g(\rho)$ in this polynomial. Taylor's theorem now gives a
lower bound $c_g r^k\xi_n-O_g(r^{k+1})$ for the left side of
\eqref{eq:thin}. But the right side of \eqref{eq:thin}, divided by $r^k\xi_n$, is
bounded by $2C_p R_m^{n+1-k}/\xi_n$ since $\rho<R_m^n$ and $r\ge R_m$.
This tends to zero by \eqref{eq:radii} for $n\ge k$. The Taylor
remainder after the same division is $O_g(r_0/\xi_n)=o(1)$.

Finally, if an isolated slot occurs along a subsequence, pass to a
fixed index among the first $M$. The two graph points in the limit
coincide or are opposite. Lemma~\ref{lem:geometry} forces coincidence
at the isolated vertex and the plus sign. This vertex is separated
from all paths. Hence the slots are actually equal and $0=b_g+Qh$
forces $b_g=0$. This proves the last assertion.
\end{proof}

\begin{theorem}\label{thm:analytic}
For each $p\ge2$ the sets of Section~\ref{sec:layers} admit no measurable
equidecomposition, even modulo null sets, by any finite family of
smooth diffeomorphisms for which a flat difference from a linear map
at zero implies equality with it in a neighbourhood of zero. This
applies in particular to real analytic diffeomorphisms. A single
volume-preserving smooth diffeomorphism carries $A$ onto $B$.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:select}. The flatness condition passes to inverses,
since a flat error in the inverse gives a flat error for the map by
composition. On a sufficiently late selected block every map that makes
contact, in either direction, agrees there with its orthogonal
linear part. In particular it fixes $r,y$ and preserves the block. The local
coordinates satisfy the real equality
\begin{equation}\label{eq:localarrow}
 \copyeq{t' = sigma_g t - h dot delta = sigma_g t - 2(ia+jl), h=iv+jw}{
 t'=\sigma_g t-h\cdot\delta=\sigma_g t-2(ia+jl),
 \qquad h=iv+jw.}
\end{equation}
Indeed the congruence holds by \eqref{eq:rigid}, and all terms in the
first equality tend uniformly to zero. By \eqref{eq:element} and Fubini,
almost every slice at fixed $r,y$ in this positive-volume block has a
measurable bijection modulo null sets between its interval sheets.
Indeed, the forward contact condition keeps all images on the slice
and the inverse condition rules out arrivals from outside. Apply
Fubini to the finitely many pieces on both sides and to the two null
exceptions. Reverse the coordinate on every $-I$ sheet. This amounts
to pre- or post-composing a rule with $t\mapsto-t$. All moves belong to
$\D(a,l)$ and the sheets are exactly those forbidden in
Lemma~\ref{lem:mirror}.

For the smooth map let $c=R_m u(\theta_{b_m},y_m)$ in each layer and
put $w_0=R_m/(100pL)$. The cubes $|x-c|_\infty\le w_0$ are disjoint
and avoid all other slots. Indeed different radii are separated by
a fixed fraction of the larger, and different centres in this layer
by at least $R_m/L$ using the planar chord. Every point of the
positive root and its rotation up to angle $2\rho$ lie in the central
half of its cube, since the distance from $c$ is
$O_p(R_m^{n+1}+R_m\rho)$. Shrink $r_0$ as necessary from the first
stage. Use a smooth cutoff $\chi$ supported in $[-1,1]$, identically
one on $[-1/2,1/2]$. The functions and vector fields
\begin{equation}\label{eq:field}
 \copyeq{H_c=pi a (x_1^2+x_2^2) product_i chi((x_i-c_i)/w_0), X_c=(-d_2 H_c,d_1 H_c,0,...,0)}{
 \begin{aligned}
 H_c(x)&=\pi a(x_1^2+x_2^2)\prod_{i=1}^p\chi((x_i-c_i)/w_0),\\
 X_c&=(-\partial_2H_c,\partial_1H_c,0,\ldots,0)
 \end{aligned}}
\end{equation}
give rotation through $a$ turns in time one there. For each fixed $j$,
$\|D^jX_c\|_\infty\le C_{p,j} a w_0^{-j-1}$. These bounds are summable
over the layers since $a<\rho<R_m^n$ and $r_0<L^{-n}$.
The sum is smooth, compactly supported, divergence free and flat at
zero. Its time-one flow preserves volume, carries the positive slots
to their target slots and fixes every other point of $A$.
\end{proof}

This proves the failure of measurable replacement already for the
isometries of the plane. The next two sections identify the cost of
changing the regularity of the maps.

\section{Why four maps fail on the layers}\label{sec:fourlower}

Write $u=a/l$ in this section, reserving $u(t,y)$ for the parametrization
of directions. Divide all local angles by $l$. Keep the slot labels,
including the two different roles of the positive root. Use the term
\emph{arrow} for a choice of source slot, target slot and rule
\begin{equation}\label{eq:arrow}
 \copyeq{x' = sigma x - 2(iu+j), h=iv+jw in Lambda, max norm of h <= 7}{
 x'=\sigma x-2(iu+j),\qquad h=iv+jw\in\Lambda,\quad
 \|h\|_\infty\le7.}
\end{equation}
Composition of labels uses the signs, so $(\sigma',h')$ after
$(\sigma,h)$ gives $(\sigma'\sigma,h'+\sigma'h)$. A walk is allowed
to traverse formal inverses and to ignore the interval restrictions.
For walks we identify the source and target labels at the same
slot, even at the positive root. A transport is a probability
measure on pairs of labelled coordinates with the two normalized
length marginals, supported on the graphs of the specified arrows.
If there are $s$ slots, each of its source and target intervals has
mass $1/s$. The mass from one coordinate may be split.

\begin{lemma}\label{lem:arrows}
For irrational $u$, neither a transport nor an all-point bijection
with arbitrary pieces exists for a list of arrows satisfying at least
one of the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every sign is positive.
\item The $h$-labels of positive-sign closed walks based at the positive
root span a rational space of dimension at most one.
\end{enumerate}
\end{lemma}

\begin{proof}
In (i), superimpose all intervals on the circle of length two. Put
$R(t)=t+2u$, $i_0=1_{[0,1]}$, $j_0=1_{[u,1+u]}$. Each arrow is a
power of $R$. For a transport assign overlaps to the first possible
arrow and take source densities with respect to length, multiplying
by the number of slots. They are bounded since their sum within
a source sheet is its indicator. Counting signed crossings as in
Section~\ref{sec:circle}, common intervals cancel and we get a
bounded measurable real function $V$ with
\begin{equation}\label{eq:rotflux}
 \copyeq{V(t)-V(R^(-1)t) = i_0(t)-j_0(t)}{
 V(t)-V(R^{-1}t)=i_0(t)-j_0(t).}
\end{equation}
The floor $v_0=\lfloor V\rfloor$ still solves the equation. In the
all-point case we have a bounded crossing count with no measurability
assumption. Off the countable orbits of endpoints set
\[
 \copyeq{v_0(t)=limsup_k sum_(r=0)^k (i_0-j_0)(R^(-r)t)}{
 v_0(t)=\limsup_{k\to\infty}\sum_{r=0}^k(i_0-j_0)(R^{-r}t).}
\]
The partial sums are bounded by twice the bound on the crossing
count, by telescoping. They involve only the two interval indicators
and hence are measurable. Removing the first term gives the same
sequence of partial sums evaluated at $R^{-1}t$ with its index
shifted by one. Thus the limsup is a bounded measurable integer
solution almost everywhere, without any integration over arbitrary
pieces. In both cases
$v_0(t)-v_0(-t-2u)$ satisfies \eqref{eq:flux} with $a=u,l=1$.
Indeed $i_0(t)+i_0(-t)=1$ and $j_0(-t)=1-j_0(Rt)$ almost
everywhere. Adding the equations for $v_0$ at $t$ and $-t$ gives
the divergence $j_0(Rt)-j_0(t)$, while reversal of the edge
negates $v_0(t)-v_0(-t-2u)$.
As before the resulting invariant integer would equal $-1/2$.

In (ii), the positive closed walks act at the root by translations
forming a cyclic group, since their labels form a subgroup of a
rational line in $\Z^3$. Take its positive period $T$ or put $T=2$
if the group is trivial. Every negative closed walk acts by $s-t$
modulo $T$, with the same $s$. Take $s=0$ if there is none.
Then $T,s\in 2u\Z+2\Z$. The function
$\phi(t)=\cos(2\pi(t-s/2)/T)$ is invariant under every closed walk.
Transport it to each slot along a fixed return path to the root,
and use zero on other components. The resulting functions take
equal values at the two ends of every arrow. Yet cancellation of the
common sheets leaves the nonzero difference
\begin{equation}\label{eq:period}
 \copyeq{integral_I phi - integral_J phi = (2T/pi) sin(pi/T) sin(pi u/T) sin(pi(1+u-s)/T) != 0, I=[0,1], J=[u,1+u]}{
 \int_0^1\phi(t)\dd t-\int_u^{1+u}\phi(t)\dd t
 =\frac{2T}{\pi}\sin\frac{\pi}{T}\sin\frac{\pi u}{T}
                  \sin\frac{\pi(1+u-s)}{T}\ne0.}
\end{equation}
Indeed $1,u,1+u-s$ each have an odd coordinate in the basis $u,1$
of $u\Z+\Z$ and cannot be multiples of $T$. This excludes a transport.

Restrict to slots connected to the root. In the actual bipartite
graph of points, every connected component is finite. In return-path
coordinates its points lie in finitely many bounded intervals and
have coordinates $t+kT$ or $s-t+kT$, $k\in\Z$, from one starting
value $t$. An arbitrary bijection would yield a Borel one by choosing
the first perfect matching on each finite component ordered by side,
slot and coordinate. The tests are Borel since finite neighbourhoods
are found by finitely many words and one stops when no point is added.
The arrows preserve length, so the same integral contradiction applies
on these slots.
\end{proof}

\subsection{The rank restriction}
Suppose at most four forward maps give a bijection on a selected
block and also cover it in the reverse direction. For a contact in
the block assign the arrow given by its slots and
\eqref{eq:rigid}, even if its coordinate rule holds only approximately.
Use only forward maps having contacts. We may allow exceptional null
sets if the pieces are measurable. The isolated slot has positive
volume, hence one linear part is the identity. If a negative sign
occurs, fix such a map $g_0$. The rational space
\begin{equation}\label{eq:space}
 \copyeq{H = span_Q(b_g for positive signs, b_g-b_(g_0) for negative signs), dim H <= 2}{
 H=\operatorname{span}_{\Q}\big(\{b_g:\sigma_g=1\}
           \cup\{b_g-b_{g_0}:\sigma_g=-1\}\big),\qquad \dim H\le2,}
\end{equation}
is spanned by at most two nonzero listed vectors. In fact the
identity linear part has $b_g=0$ by independence of the angles, and
the term for $g_0$ is zero.
A closed walk of positive sign satisfies
$0=b_{\rm tot}+Qh_{\rm tot}$ by composing the slot identities.
Modulo $H$ all positive labels $b$ vanish, and the negative labels,
also for inverse steps, are all $b_{g_0}$. They cancel in pairs.
Consequently $Qh_{\rm tot}$ lies in $H$ and in the plane
\[
 \copyeq{span_Q Q Lambda = {x : q_3 x_1=q_1 x_3}}{
 \operatorname{span}_{\Q}Q\Lambda=\{x\in\Q^3:q_3x_1=q_1x_3\}.}
\]
The slope $q_3/q_1$ increases strictly. A fixed plane $H$ can
therefore equal this plane for at most one stage. If $\dim H<2$
there is nothing to exclude. There are only finitely many sublists
of the original family, and hence finitely many $H$. Eventually
every intersection has dimension at most one. Since $Q$ is invertible,
the same bound holds for the span of the closed-walk labels. Thus (i) or (ii) of Lemma~\ref{lem:arrows}
always applies. Including inverse maps in Lemma~\ref{lem:select}
has cost no extra generator in \eqref{eq:space}.

In particular the exact maps of Theorem~\ref{thm:analytic} cannot
give an all-point bijection with four arbitrary pieces. Fix any slice
of the selected block and use Lemma~\ref{lem:arrows}. Thus five is the
exact all-point minimum for this pair in the isometry group and also
among real analytic diffeomorphisms.

\subsection{Stability under small errors}\label{sec:smallerror}
There is a convenient way to obtain all the uniformity needed below.
Fix $u_*=1/\sqrt{2}$. Once the slots of stage $n$ are known, there
exists $\eta_n\in(0,1)$ such that for $|u-u_*|<\eta_n$ no list as
in Lemma~\ref{lem:arrows} in any layer has a transport even with the
following allowances. Keep the source marginal exact, allow total
variation error $\eta_n$ on the target marginal, and error $\eta_n$
in the real formula \eqref{eq:arrow}. Otherwise, with all errors and
$|u-u_*|$ tending to zero, take a subsequence with the same layer and
list. They range over finite sets. On finitely many labelled copies
of $[-1,2]^2$ take a weak limit. The interval marginals converge to
the prescribed ones and the support is on the exact arrows at $u_*$,
by continuity and finiteness. This contradicts Lemma~\ref{lem:arrows}.
The choice of $\eta_n$ precedes that of $r_0$.

Impose $r_0<\eta_n^2$ and $|a/l-u_*|<\eta_n$ in the construction.
Suppose all surviving maps, including inverses, satisfy at arbitrarily
late common stages
\begin{equation}\label{eq:tiny}
 \copyeq{sup_(|x|<=3r_0) |F_g(x)| <= rho^2}{
 \sup_{|x|\le3r_0}|F_g(x)|\le\rho^2 .}
\end{equation}
There is no measurable equidecomposition with at most four of the
forward maps, even modulo null sets. Indeed, the selected block
cannot exchange points with another block by \eqref{eq:separation}.
The normalized error in \eqref{eq:arrow} is
$O_p(\rho^2/(R_m l))=O_p(r_0)$. Indeed the planar component
has length at least $R_m/2$, $l>\rho/3$ and
$\rho/R_m<R_m^{n-1}\le r_0$. Project normalized volume on the entire
block and its paired image to their two slot and angle coordinates.
By \eqref{eq:element} the source marginal is exact. Since
$Dg(x)=W_g+O_g(r_0)$, change of variables on the pieces gives
relative density error $O_{\G}(r_0)$ on the target for the fixed
family $\G$. The same bound holds for total variation after projection.
Both errors are less than $\eta_n$ eventually. This contradicts the
choice of $\eta_n$. Here the requirement of measurable pieces matters.

\section{Quasianalyticity and the number of transformations}\label{sec:gevrey}

Let $M_j=j!m_j$, where $m_0=m_1=1$ and $m_j/m_{j-1}$ is positive
and nondecreasing. Write $\mathcal C_M$ for the smooth maps satisfying
on every compact set
\begin{equation}\label{eq:weight}
 \copyeq{norm of D^j f <= C A^j M_j, M_j=j! m_j, j>=0}{
 \norm{D^j f}\le C A^j M_j,\qquad j\ge0,}
\end{equation}
with constants depending on the set and map. For a diffeomorphism
we require this also of the inverse. The placement of the factorial
in the hypothesis is relevant.

\begin{theorem}\label{thm:dc}
For the same compact pair in each dimension $p\ge2$, the following
are equivalent for every such weight.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\copyeq{sum_(j>=1) M_(j-1)/M_j < infinity}{\sum_{j\ge1} M_{j-1}/M_j<\infty}$.
\item Finitely many $\mathcal C_M$ diffeomorphisms suffice for a
measurable equidecomposition modulo null sets.
\item At most five volume-preserving $\mathcal C_M$ diffeomorphisms
suffice for a Borel equidecomposition at all points.
\end{enumerate}
\end{theorem}

\subsection{Two derivative estimates}
We recall the relevant estimate of Bang in the form of
\cite[Lemma~2.1]{NSV}. See also the Denjoy--Carleman theorem
\cite[Theorem~3.6]{Rainer}. On a line normalize a scalar function
by rescaling the argument and value so that $|f^{(j)}|\le M_j$.
Put $\mu_j=M_j/M_{j-1}$ and
$b(t)=\sup_{j\ge0}|f^{(j)}(t)|/(e^j M_j)$. The tails vanish uniformly,
so $b$ is continuous. For $q\ge1$,
\[
 \copyeq{b(t+h) <= max(b(t),exp(-q)) exp(e |h| mu_q)}{
 b(t+h)\le\max\{b(t),e^{-q}\}\exp(e|h|\mu_q).}
\]
For $j<q$ use Taylor's formula through the remainder of order $q-j$
and $M_{j+i}/M_j\le\mu_q^i$ for $i\le q-j$. After normalization,
the ordinary terms are bounded by $b(t)(e|h|\mu_q)^i/i!$ and the last
by the corresponding term with $e^{-q}$ in place of $b(t)$. For $j\ge q$
use $e^{-q}$ directly. Starting from a flat point, to reach
$|f|\ge e^{-k}$ one must therefore travel a distance at least
\begin{equation}\label{eq:bang}
 \copyeq{distance >= (1/e) sum_(j>k) M_(j-1)/M_j}{
 \frac1e\sum_{j>k}\frac{M_{j-1}}{M_j}.}
\end{equation}
Indeed the successive first passages from $e^{-j}$ to $e^{1-j}$
by $b$ require disjoint intervals of the indicated lengths. On a ball
the rescalings on radial lines can be taken uniform. Divergence now
excludes (ii) by Theorem~\ref{thm:analytic}.

We will use time-one maps of compactly supported vector fields $X$
satisfying \eqref{eq:weight}. For background on stability under
ordinary differential equations see \cite{RS}. We give the estimate
to avoid requiring any closure assumption under differentiation.
For $a_i\ge1$, $\sum_{i=1}^h a_i=j$, log convexity gives
$m_h\prod_i m_{a_i}\le m_j$ by iterating
$m_r m_s\le m_{r+s-1}$. For the flow $\Phi_t$ define
$u_j(t)=\sup_x\norm{D^j\Phi_t(x)}/M_j$ for $j\ge1$.
The integral equation and the chain rule give
\begin{equation}\label{eq:flow}
 \copyeq{u_j(t) <= 1_(j=1) + C integral_0^t sum_(h=1)^j A^h sum_(a_1+...+a_h=j, a_i>=1) product_i u_(a_i)(s) ds}{
 u_j(t)\le 1_{\{j=1\}}+
 C\int_0^t\sum_{h=1}^j A^h
 \sum_{\substack{a_1+\cdots+a_h=j\\ a_i\ge1}}
 \prod_i u_{a_i}(s)\dd s.}
\end{equation}
Here an ordered composition has coefficient $j!/(h!\prod_i a_i!)$
before normalization, by ordering the blocks of a partition. These
inequalities are majorized coefficientwise by the solution of
$\dot y=CAy/(1-Ay)$, $y(0,z)=z$. Indeed only the linear term
involves the same coefficient, so induction and the scalar integral
inequality suffice. Since $ye^{-Ay}=ze^{-Az}e^{CAt}$, the solution at
$t=1$ is analytic in $z$ near zero. Its coefficients grow at most
exponentially. Apply the same argument to $-X$ for the inverse.

\subsection{Five corrected maps}
Assume convergence in Theorem~\ref{thm:dc}(i). There is a cutoff
as in \eqref{eq:field} with $\|\chi^{(j)}\|_\infty\le B_j$, where
$B_0=1$, $B$ is log convex and
\begin{equation}\label{eq:room}
 \copyeq{lim_(j to infinity) (B_(j+1)/M_j)^(1/j)=0}{
 \lim_{j\to\infty}(B_{j+1}/M_j)^{1/j}=0.}
\end{equation}
To see this, write $r_i=M_{i-1}/M_i$. Choose $\epsilon_k>0$ with
$\sum_i\min(r_i,\epsilon_k)<2^{-k}$. Set
$d_{i+1}=\sum_{k\ge1}\min(r_i,\epsilon_k)$ and $d_1=d_2$.
This is nonincreasing and summable, with $d_{i+1}/r_i\to\infty$.
Scale to total sum less than $1/8$. Then $B_j=(d_1\cdots d_j)^{-1}$
has \eqref{eq:room}, by taking geometric means. Convolve
$1_{[-3/4,3/4]}$ with the law of a sum of independent uniforms on
$[-d_i,d_i]$. Place one distributional derivative on each of the first
$j$ densities, at cost $1/d_i$ in variation. A further density gives
continuity, proving the bound at all orders.

For any slot of a layer use its own cube as in \eqref{eq:field} and
rotate through $\pm v_0$ with $|v_0|<\rho$. The product rule and
$B_jB_k\le B_{j+k}$ give
\[
 \copyeq{norm of D^j X_c <= |v_0| (C_p/w_0)^(j+1) B_(j+1)}{
 \|D^j X_c\|_\infty\le |v_0|(C_p/w_0)^{j+1} B_{j+1}.}
\]
At each fixed width the factor after $|v_0|$, divided by $M_j$, has
finite supremum by \eqref{eq:room}. In each layer choose $a'$ such that
$a'/l\in(0,1)$ is rational with odd reduced denominator, and
$v_0=a'-a$ so small that the bound is at most $2^{-n}M_j$ for all
$j$. Such choices are dense. The odd denominator is essential here because the pieces must
cover the endpoints. Use Lemma~\ref{lem:mirror} at $a'$, then
subtract $v_0$ from the output. The four rules now land exactly
in $J$ and are
\begin{equation}\label{eq:correct}
 \copyeq{t-v_0, t+2a+v_0, 2a-t+v_0, 2l-t-v_0}{
 t-v_0,\qquad t+2a+v_0,\qquad 2a-t+v_0,\qquad 2l-t-v_0.}
\end{equation}

For $i=0,1,2,3$ let $U_i$ be the time-one flow of the sum of the
fields specified in the table, one per layer. The fields are summed
separately for each $i$. All derivatives converge uniformly since
$\sum n2^{-n}<\infty$. The rotations $R_{\alpha_i}$ act in the first
plane. The reflection of Section~\ref{sec:layers} is the fifth map.
\begin{center}
\begin{tabular}{lll}
\toprule
Map & Slot at which the correction acts & Correction in turns\\
\midrule
$U_0$ & Positive root & $-v_0$\\
$R_{\alpha_1}\circ U_1$ & Last interior slot on $T$ & $+v_0$\\
$R_{\alpha_2}\circ U_2$ & Last interior slot on $D$ & $+v_0$\\
$R_{\alpha_3}\circ U_3$ & Last interior slot on $E$ & $-v_0$\\
\bottomrule
\end{tabular}
\end{center}
The final steps have the asserted indices by Lemma~\ref{lem:slots}.
Use the routing of Section~\ref{sec:layers} according to
\eqref{eq:correct}. No intermediate step picks up a correction. Indeed the three
corrections preceding rotations are supported at the three distinct
last interior slots. The first correction is used at the positive
root only for the direct move. All sectors and their correcting
arcs lie inside the central halves of their own cubes by the
estimate preceding \eqref{eq:field}. Unused points away from
the positive root stay fixed under $U_0$.
The assignments are Borel by the rational case of
Lemma~\ref{lem:mirror} and countability of the layers. The flow
estimate proves (iii), which implies (ii). This completes the proof of
Theorem~\ref{thm:dc}.

\subsection{Prescribing the Gevrey transition}
Use $G^s$ for $M_j=(j!)^s$. Write $m(s)$ for the least number of
$G^s$ diffeomorphisms in a measurable equidecomposition modulo null
sets, with value $\infty$ if none exist. All upper bounds below
hold with volume preservation, Borel pieces and no exceptional points.

\begin{theorem}\label{thm:gevrey}
For each $\copyeq{s_0 > 1}{s_0>1}$ and $\copyeq{d in {1,5}}{d\in\{1,5\}}$ the construction can be made so that
\begin{equation}\label{eq:threshold}
 \copyeq{m(1)=infinity, m(s)=5 for 1<s<s_0, m(s_0)=d, m(s)=1 for s>s_0, d in {1,5}}{
 m(s)=
 \begin{cases}
 \infty &s=1,\\
 5 &1<s<s_0,\\
 d &s=s_0,\\
 1 &s>s_0.
 \end{cases}}
\end{equation}
One may also arrange either $\copyeq{m(s)=5}{m(s)=5}$ for every finite $\copyeq{s > 1}{s>1}$ or
$\copyeq{m(s)=1}{m(s)=1}$ for every $\copyeq{s > 1}{s>1}$.
\end{theorem}

\begin{proof}
Put $\kappa=1/(s_0-1)$, using $\kappa=1$ for the two constant cases.
After fixing $D_n$ and $\eta_n$ take $r_0$ small enough that
$Z=\log(1/r_0)\ge\max\{n^2,(100pL^n)^{n(1+\kappa)}\}$.
Set $\rho=e^{-\lambda}$ using the following choices.
\begin{center}
\begin{tabular}{lc}
\toprule
Desired values at and above the transition & $\lambda$\\
\midrule
$d=5$ & $r_0^{-\kappa}/Z$\\
$d=1$ & $Zr_0^{-\kappa}$\\
Always five for finite $\copyeq{s > 1}{s>1}$ & $Z^2$\\
Always one for $\copyeq{s > 1}{s>1}$ & $r_0^{-n}$\\
\bottomrule
\end{tabular}
\end{center}
At fixed $n$ we can further shrink $r_0$ so that
$\lambda>100(n^2+D_n)Z$ and all preceding choices, including
Section~\ref{sec:smallerror}, hold.

For fixed $\copyeq{s > 1}{s>1}$ put $\beta=1/(s-1)$. A flat $G^s$ function near zero
is bounded by $C\exp(-c|x|^{-\beta})$. Indeed Taylor's remainder is at
most $C(A|x|)^j(j!)^{s-1}$, and one can take $j$ the integer part
of $(2A|x|)^{-\beta}$. Hence if $\lambda=o(r_0^{-\beta})$ then
\eqref{eq:tiny} holds for the finite family. The lower bound of five
follows, and Theorem~\ref{thm:dc} supplies five maps.

For the other direction use the one-map construction of
\eqref{eq:field} with a cutoff at the actual width $w=w_0$.
Convolve $1_{[-3w/4,3w/4]}$ with the uniforms of radii
$(K+i)^{-s}$ for $i\ge1$, where
$K=\lceil(8/((s-1)w))^\beta\rceil$. Their sum is at most $w/8$.
The derivative bound at order $j$ is
$((K+j)!/K!)^s\le 2^{s(K+j)}(j!)^s$.
In the field use $\chi_w(x_i-c_i)$ without further rescaling.
The product rule gives
\begin{equation}\label{eq:gevfield}
 \copyeq{norm of D^j X_c <= C A^j (j!)^s exp(-lambda+C' w^(-beta))}{
 \|D^j X_c\|_\infty\le C A^j(j!)^s\exp(-\lambda+C'w^{-\beta}),}
\end{equation}
where the extra derivative contributes at most a factor $(j+1)^s$
absorbed into $C A^j$. If $(100pL^n/r_0)^\beta=o(\lambda)$ then
$w^{-1}\le100pL^n/r_0$ makes the exponent at most $-\lambda/2$
eventually. The sum satisfies the required bounds and so does the flow
by \eqref{eq:flow}. This gives one map.

The two tests apply on the indicated sides of each entry in the table.
In particular $(100pL^n)^\kappa/Z\to0$, which gives one map at equality
in the second row. The divisor $Z$ in the first row gives the opposite
endpoint. At $s=1$ use Theorem~\ref{thm:analytic}.
\end{proof}

\begin{corollary}\label{cor:narrow}
For any of the pairs in Theorem~\ref{thm:gevrey}, and any countable
family of nonquasianalytic classes as above, there is a nonquasianalytic
class contained in them all in which the minimum is five.
\end{corollary}
\begin{proof}
Choose increasing integers $k_n$ with $e^{-k_n}<\rho^2/n$ at stage $n$
and integers $K_n\ge(k_n+2)^2$. Put $w_1=1$ and for $j\ge2$ put
\[
 \copyeq{w_j=sum_(n>=2) 2^(-n) 1_(j<=K_n)/(1+log K_n) + sum_a c_a w^(a)_j}{
 w_j=\sum_{n\ge2}\frac{2^{-n}1_{\{j\le K_n\}}}{1+\log K_n}
        +\sum_{a\ge1} c_a w^{(a)}_j,}
\]
where $w^{(a)}_j=m^{(a)}_{j-1}/m^{(a)}_j$ for the prescribed weights.
Take $c_a>0$ with $\sum_a c_a(1+\sum_j w^{(a)}_j/j)<1/2$.
Then $w_j$ decreases weakly, $\sum_j w_j/j<\infty$, and
$\sum_{j>k_n}w_j/j\ge 2^{-n}/4$ by integrating $1/x$ up to $K_n+1$.
Set $m_0=1$ and $m_j/m_{j-1}=1/w_j$. Since $M_j\le c_a^{-j}M^{(a)}_j$, the class
is contained in each prescribed one. For any flat remainder of this
class, \eqref{eq:bang} on normalized radial lines gives
$\sup_{|x|\le3r_0}|F(x)|\le C_F e^{-k_n}$ eventually, since
$r_0=o(2^{-n})$. Thus \eqref{eq:tiny} applies, and
Theorem~\ref{thm:dc} gives attainment.
\end{proof}

\section{Transferring a choice of ends}\label{sec:transfer}

We now turn to the lower bound on the number of initial moves on the
line. The main difficulty occurs for translations with two independent
integer parameters left after quotienting by a lattice. We prepare the
matching argument separately from the geometry of this quotient.

\subsection{Measured graphs and null sets}
Use two tagged copies of the input sets, called left and right. Form
$G_0$ by joining $a$ on the left to each permitted image on the right,
discarding parallel edges. An all-point equidecomposition gives a
perfect matching, which need not be measurable. A measurable matching
gives pieces by taking the first map realizing each matched edge.

We use bounded-degree graphings on standard probability spaces.
Their edges are given by countably many measure-preserving Borel
partial bijections. Statements about such graphs are on invariant
conull sets, with respect to the completed measures. A graphing is
hyperfinite if its component relation is an increasing union of
finite Borel equivalence relations there. We pass to Borel versions of measurable data on conull sets. A
countable family of exceptional sets is removed together with its
saturation, so identities can be used at every vertex of each
remaining component. The following facts specify the measured
results we use.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Actions of countable amenable groups are hyperfinite modulo
null sets by the Connes--Feldman--Weiss theorem \cite{CFW}. For a
$\sigma$-finite invariant measure use an equivalent probability
and the nonsingular version. Restrictions, adding finitely many
tags with arbitrary tag changes, and taking subrelations preserve
hyperfiniteness, as is seen on the finite approximations.
Normalize the sum of the original measures on the actual vertex
sets to obtain the graphing measure.
\item A hyperfinite graphing has at most two ends per component almost
everywhere \cite[p.~6]{BKS}. An end is a class of simple rays whose
tails stay in the same component after every finite deletion.
\item In a hyperfinite bipartite graphing an arbitrary perfect
matching gives a measurable perfect fractional matching
\cite[Lemma~2.3]{BKS}. This is a nonnegative edge weight with incident
sum one at each vertex. Take an extreme point $\phi$ in this convex
set. It exists by weak compactness in the edge $L^2$ space, since
the edge measure is finite, weights lie in $[0,1]$ and incident
summation is bounded. By \cite[Lemma~4.2]{BKS} the positive edges
are disjoint matched edges of weight one and vertex-disjoint double
rays of weight $1/2$. We call these the original double rays.
\item If the support of a perfect fractional matching is hyperfinite
and has no two-ended components almost everywhere, one can round
measurably on the support. Here use \cite[Definition~3.2 and
Theorem~3.3]{BKS} with demand one and capacity \emph{two}, so all
positive edges, even those of weight one, count as support.
\end{enumerate}

The groups below are abelian or finite extensions of abelian groups.
Lebesgue inputs can be replaced by Borel representatives off the
saturation of a null set by the countable group of initial moves.
When finitely many new moves yield a measurable matching modulo null
sets, saturate the exceptional set under the group of all the moves,
including the original ones and inverses. Restore the initial arbitrary
matching there. All subsets of the resulting null set are Lebesgue
measurable, and this gives an all-point solution. If the whole input
is null the same observation suffices from the start. Sectionwise
arguments below restore the exceptions only after the final list of
moves is fixed.

\subsection{Separators and paths}
Here are details of the choices on two-ended components. We give them
also for use with subgraphs of the square grid. In each component let
$R$ be the least ball radius for which removal of some closed ball
leaves two infinite components. Such balls exist by enlarging a finite
separator. Among their centres choose a maximal set at mutual
distances greater than $2R+12$. This is measurable. On each radius
stratum colour the finite-distance conflict graph by the shortest
finite prefix of an injective Borel binary labelling that distinguishes
a vertex from all its neighbours. Take the colours in sequence,
retaining a point if not blocked by earlier choices. All connectivity,
finiteness and end tests here are countable tests with finite paths
and balls. Labels may also be used to order any finite set.

The retained balls are disjoint connected separators. They are linearly
ordered up to reversal, with only finitely many between any two. To
see this, temporarily name the ends. Another ball lies wholly in one
of the infinite sides. A ball in a finite branch could not separate
the ends, since the first ball is connected. If the second is on
the positive side of the first, its positive side is strictly contained
in that of the first. This follows by joining the first ball to the
negative side without meeting the second. A path between two balls
meets all intervening ones. The part between two separators is finite,
since deleting both leaves only finitely many components and a third
infinite region would give another end.

Almost surely the sequence is infinite in both directions. Otherwise
every point of such a component could send total mass one divided
among its one or two terminal centres. Some point would receive infinite
mass. The integrals of mass sent and received agree by partitioning
the component relation into graphs of countably many partial
measure-preserving bijections and summing nonnegative integrals.
Thus such recipients form a null set, as does their saturation.

Two consequences will be used.
\begin{enumerate}[label=\textup{(\roman*)}]
\item One can select measurably an unoriented simple double ray
connecting the two ends, called a spine. Join consecutive balls by
shortest paths and join the two endpoints in each ball by a simple
path inside it, possibly a single vertex. Choose ties by the least
label sequence allowing both orders. The interiors of the connecting
paths lie in disjoint intervening regions.
\item A double ray with both tails going to the same end can be
matched measurably with its own edges. It meets all sufficiently
far separators toward that end and no sufficiently far ones toward
the other. Indeed each fixed vertex lies between two sufficiently
distant separators, as is seen by a finite path to one separator.
Pick the extreme separator met toward the other end and the least
vertex in the finite intersection. Match that vertex to the lesser
of its two neighbours on the ray, then continue alternately on both
remaining rays.
\end{enumerate}
These constructions require no choice of a distinguished vertex of
the whole component.

\subsection{An auxiliary graph}
For a bipartite graph $G$ let $G^{[k]}$ join opposite sides at
$G$-distance at most $k$. First observe that a one-ended component
family of a hyperfinite graphing $G$ with measurable perfect fractional
matching $\phi$ can be matched in $G^{[3]}$. On the left give a
small fixed symmetric weight to each pair of distinct vertices with
a common right neighbour in $G$ and put the balance on the diagonal.
Bounded degree permits a strictly positive diagonal. For example, if $\Delta\ge1$ bounds the degrees, each row has at
most $\Delta(\Delta-1)$ such neighbours and we can give each weight
$1/(2\Delta^2)$. The resulting matrix $K$ has row and column sums
one, so
\begin{equation}\label{eq:kernel}
 \copyeq{psi(a,b)=sum_(a') K(a,a') phi(a',b)}{
 \psi(a,b)=\sum_{a'} K(a,a')\phi(a',b)}
\end{equation}
is a perfect fractional matching. For any $G$-edge $ab$ choose $a'$ with $\phi(a',b)>0$.
Then $K(a,a')>0$. Conversely a positive summand gives a walk
from $a$ to $a'$ of length at most two followed by the edge $a'b$.
Thus the support contains $G$ and lies in $G^{[3]}$. It has the same ends, by replacing the extra edges by
paths of length at most three outside a prescribed finite set when
their endpoints are outside its three-neighbourhood. Apply (d).
For a finite component use the first perfect matching, which exists
by the finite marriage theorem.

\begin{lemma}\label{lem:transfer}
Let $G_0$ be as above with a measurable perfect fractional matching.
Let $H$ be a bounded-degree auxiliary graph. Give each left vertex
$a$ a point $y_a$ of $H$ and each vertex $z$ of $H$ a nonempty finite
set $P(z)$ of left vertices, with $a\in P(y_a)$. Assume uniformly
bounded multiplicities in both directions for this incidence. Suppose
the data are measurable, with exceptional sets removable on both
sides, and that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $y_a,y_{a'}$ have uniformly bounded $H$-distance whenever
$a,a'$ share a right neighbour in $G_0$,
\item $H$ has at most two ends per component, and when $y_a$ is in
a two-ended component, one of its ends is assigned measurably at $a$,
consistently for every pair in \textup{(i)}.
\end{enumerate}
Fix one $G_0$-neighbour $b(a)$ measurably at each $a$. Add to $G_0$
all edges
\begin{equation}\label{eq:addedge}
 \copyeq{a adjacent to b(a'), a in P(z), a' in P(z'), dist_H(z,z') <= 1}{
 a\ \sim\ b(a'),\qquad a\in P(z),\quad a'\in P(z'),\quad
 \dist_H(z,z')\le1.}
\end{equation}
If the resulting $G$ is a hyperfinite graphing, there is a measurable
perfect matching in $G^{[3]}$ modulo null sets.
\end{lemma}

\begin{proof}
Use an extreme $\phi$ on $G_0$ and extend it by zero to $G$.
Finite and one-ended components have just been handled. In a two-ended
component retain the edges of weight one and use (ii) of the separator
construction on double rays whose tails go to the same end of $G$.

On any remaining double ray list the successive left vertices $a_i$
temporarily in either order. Join $y_{a_i}$ to $y_{a_{i+1}}$ by
bounded paths in $H$ as in the hypothesis. This walk is proper, since
bounded neighbourhoods of finite sets are finite and each auxiliary
vertex represents only finitely many of the $a_i$. Its tails define
different ends of $H$. Indeed, let $J$ be a finite set separating the
tails in $G$. Delete the finitely many $z$ for which $P(z)$ meets the
two-neighbourhood of $J$. A connection of distant $y_{a_i}$ on the
two tails avoiding this deletion would yield a connection in $G$
avoiding $J$, since one step lifts by \eqref{eq:addedge} to at most
two steps between \emph{any} choices of representatives. This is
impossible. The assigned end now directs the double ray consistently.
Match each left vertex to its next right neighbour in that direction.
The choice is measurable. For a separating ball in the auxiliary
component, test which tail is eventually in the assigned infinite
side, a countable test. Bounded paths between consecutive auxiliary
points can be fixed by the finite label order on shortest paths. This
argument uses consistency only along the sequence of left vertices
on the double ray. It does not require a common orientation for all
vertices represented in a single auxiliary component.
\end{proof}

\section{Translations with at most two excess generators}\label{sec:lattice}

Let $S$ be a nonempty finite set of translation vectors in $\R^p$.
Define
\begin{equation}\label{eq:excess}
 \copyeq{Gamma=<S-S>_Z, r=rank_Z Gamma, d=dim_R span_R Gamma, q=r-d}{
 \Gamma=\langle S-S\rangle_{\Z},\qquad
 r=\rank_{\Z}\Gamma,\qquad d=\dim_{\R}\operatorname{span}_{\R}\Gamma,
 \qquad q=r-d.}
\end{equation}
The distinction between integer rank and real dimension is essential.

\begin{theorem}\label{thm:two}
Suppose bounded Lebesgue measurable sets, possibly with finitely many
tags, are equidecomposable at all points using $S$ with arbitrary
pieces. Tag changes are allowed. If $q\le2$, there is an all-point
Lebesgue measurable equidecomposition using finitely many translations.
For $q\le1$ the original list suffices. If $\copyeq{q=2}{q=2}$, for any
$\copyeq{s_0 in S}{s_0\in S}$ the replacement list can be taken in
$\copyeq{s_0 + (1/2) Gamma + Z v}{s_0+\frac12\Gamma+\Z v}$
for a single vector $\copyeq{v in E(S)}{v\in E(S)}$.
\end{theorem}

\subsection{Coordinates and the two easy cases}
Translate the target so that $0\in S$. Choose $d$ real independent
members of an integer basis of $\Gamma$ and use a linear change of
coordinates to make them the first $d$ coordinate vectors. All moves
fix the transverse coordinates. Denote the other basis vectors in
$\R^d$ by $u_1,\ldots,u_q$. Thus for $s\in S$ the moving coordinates
are $m_s+\sum_i b_{s,i}u_i$ with $m_s\in\Z^d$, $b_s\in\Z^q$. Put
$D=\max(1,\max_s\|b_s\|_\infty)$, taking $D=1$ for $q=0$.

For $q=0$ boundedness gives finite components. For $q=1$ take the
extreme matching of Section~\ref{sec:transfer}. On a double ray,
the coefficient of $u_1$ in displacement from a reference point
is an integer defined up to an additive constant. Each level has
finitely many vertices by discreteness of $\Z^d$ and boundedness.
Steps change the level by at most $D$. Thus each tail tends to positive
or negative infinity in level. For opposite limits direct the ray
toward positive infinity. For equal limits choose the least labelled
vertex on the opposite extreme level and match from there. Both tests
are measurable and independent of the reference point.

\subsection{A finite list for all sections}
Suppose $q=2$. Write $X=\R^d/\Z^d$ and
\begin{equation}\label{eq:compact}
 \copyeq{rho(g)=g_1 u_1+g_2 u_2 mod Z^d, K=closure(rho(Z^2)), T_g x=x+rho(g)}{
 \rho(g)=g_1u_1+g_2u_2\bmod\Z^d,\quad
 K=\overline{\rho(\Z^2)},\qquad T_gx=x+\rho(g).}
\end{equation}
Here $\rho$ is injective by the basis property. The action on $K$
is free and ergodic for Haar probability $\mu$. Indeed the restricted
torus characters separate points and span a dense subspace of $L^2(K)$.
Distinct characters of $K$ have distinct restrictions to $\rho(\Z^2)$,
so the joint eigenspaces are one-dimensional. The compact group $K$
need not be connected. The doubling map has finite fibres and sends
$\mu$ to a measure absolutely continuous with respect to $\mu$.
Its kernel lies in the two-torsion of $X$, and $K/2K$ has a dense
subgroup generated by two elements of order at most two, hence has
size at most four. On each injective branch doubling and its inverse
preserve null sets in the corresponding spaces. Indeed the image
probability is normalized Haar measure on the open subgroup $2K$.
For a null set in $K$ the preimage of its image is a finite union
of translates of that null set.

A section parameter $b$ consists of the transverse coordinates and
a coset of $K$ in $X$. Choose a Borel representative $z_b\in[0,1)^d$
of the coset. This can be done by successive closed balls of diameters
tending to zero meeting the coset in nested nonempty compact sets,
then lifting to the half-open cube. Write the moving coordinates as
\[
 \copyeq{z_b + lift(x) + j, x in K, j in Z^d}{
 z_b+\widetilde x+j,\qquad x\in K,\quad j\in\Z^d,}
\]
using the same half-open lift. Only a uniformly finite set of $j$
is needed. Combine them with any given tags. Volume disintegrates
as transverse Lebesgue measure, Haar probability on $X/K$, $\mu$
and counting measure on the tags. Indeed averaging Haar measures of
cosets gives a translation-invariant probability on $X$, and the
integer translates tile the covering space. Restrict the transverse
coordinates to a bounded box.

Fix a bound $M$ for the diameter of a box containing both projected
sets. For $t\in K$ consider
\begin{equation}\label{eq:finite}
 \copyeq{v=(m+h_1u_1+h_2u_2+l lift(t))/2, m in Z^d, h_1,h_2,l in Z, |h_i|<=30D+3, |l|<=6, |v|<=M, v mod Z^d in K}{
 \begin{aligned}
 v&=\tfrac12(m+h_1u_1+h_2u_2+l\widetilde t),\qquad m\in\Z^d,\\
 & h_1,h_2,l\in\Z,\quad |h_i|\le30D+3,\quad |l|\le6,\quad
 |v|\le M,\quad v\bmod\Z^d\in K .
 \end{aligned}}
\end{equation}
The possible indices belong to a common finite set independent of
$b,t$. This list contains all used initial moves. We shall show that
for almost every fixed $b$ it suffices modulo null sets for almost
every $t$. Take a good section of the conull initial matching problem.
The original arbitrary matching exists there off a null set, since
each of its moves preserves $b$. We apply the fractional matching result on each such section, with
the measure on its two sides normalized by their total mass. In
particular the two sides have equal measure, by summing the weights
over either endpoint. If the total mass is zero there is nothing to
prove in that section.

\subsection{Doubling the grid coordinates}
Write $x_a\in K$ for the coordinate of a left point $a$ in this
section. Use auxiliary locations $y_a=2x_a$ and set
\begin{equation}\label{eq:grid}
 \copyeq{W=union_(max norm of j <=4D) T_j {2x_a : a in A}, W(x)={j in Z^2 : T_j x in W}}{
 W=\bigcup_{\|j\|_\infty\le4D}T_j\{2x_a:a\in A\},\qquad
 W(x)=\{j\in\Z^2:T_jx\in W\}.}
\end{equation}
Here $A$ denotes the left section. Draw unit horizontal and vertical
edges on $W(x)$. This graph is the orbit picture of the corresponding
graphing on $W$. In particular $W(T_gx)=W(x)-g$. If $a,a'$ share a
right neighbour, then
\begin{equation}\label{eq:shared}
 \copyeq{x_(a')=T_g x_a, y_(a')=T_(2g)y_a, max norm of g <= 2D}{
 x_{a'}=T_gx_a,\qquad y_{a'}=T_{2g}y_a,\qquad \|g\|_\infty\le2D.}
\end{equation}
They are joined on the grid in at most $8D$ steps by changing one
coordinate at a time inside the square based at $y_a$.

We will either keep this graph or enlarge part of it, with all
vertices in $W\cup(W-t)$ and all additional steps of type $\pm t$
or unit grid steps. In either case take $P(z)$ to consist of all
left points with
$z=T_jy_a-\epsilon t$ for $\|j\|_\infty\le4D$ and
$\epsilon\in\{0,1\}$. These incidences are measurable and bounded
in both directions by the finite tags and branches of doubling.
They preserve null sets in both directions. The added edges in
\eqref{eq:addedge} are given by finitely many translations with tag
changes. Indeed $2(x_{a'}-x_a)$ is a sum of a grid displacement of
maximum norm at most $8D+1$ in grid indices and a multiple of $t$
of absolute coefficient at most two. Adding twice the move from $a'$ to $b(a')$ costs at most $2D$
more in grid indices. A walk of at most three edges therefore costs
at most $3(8D+1+2D)=30D+3$ in each grid index and at most six in
the coefficient of $t$. Its endpoints are in the same section and
at distance at most $M$. Restoring the integer vector upon lifting
gives \eqref{eq:finite}. Thus the actual graph is a hyperfinite graphing by
Section~\ref{sec:transfer}. It remains to supply condition (ii) of
Lemma~\ref{lem:transfer} without losing the short paths of
\eqref{eq:shared}.

\subsection{Comparing the two sides of a path}
On the two-ended components of the grid graphing choose the spines
of Section~\ref{sec:transfer}. In the plane a spine is a proper
polygonal simple double ray. Its one-point compactification is a
Jordan curve on the sphere. Its two open sides are measurable from
the data. For instance one can test connectivity of square faces
through edges outside the path. A path in the open complement may
be perturbed to miss vertices and cross only finitely many edges
on each compact subpath. The grid lines themselves have zero area.

For every side $E$ let $d_N(E)$ denote its area fraction in
$[-N,N]^2$. There exist \emph{common} deterministic coefficients,
of finite support in each row, such that
\begin{equation}\label{eq:sides}
 \copyeq{d(E)=lim_j sum_(N>=j) a_(j,N) d_N(E), a_(j,N)>=0, sum_N a_(j,N)=1}{
 d(E)=\lim_{j\to\infty}\sum_{N\ge j}a_{j,N}d_N(E),\qquad
 a_{j,N}\ge0,\quad \sum_N a_{j,N}=1}
\end{equation}
exists for all sides in almost every realization. Enumerate both
sides of all spines measurably from the grid origin using a fixed
enumeration of the grid, padding by zeros if necessary. Multiply
coordinate $i$ by $2^{-i}$ to get a bounded sequence in the Hilbert
space $L^2(K,\ell^2)$. Take a weakly convergent subsequence. Its
weak limit lies in the norm closure of the convex hull of every tail.
Choose finite convex combinations from the $j$th tail with norm error
less than $2^{-j}$. The squared errors sum integrably. This proves
\eqref{eq:sides} without requiring that the enumeration be equivariant.
Indeed a fixed grid translation changes the original area fractions by
$O_g(1/N)$, so the limits agree after any change of origin. We intersect the
conull set with all its countably many grid translates.

If one side has value greater than $1/2$, orient the spine to keep
that side on the left. Call the other spines balanced. Their existence
is invariant, so either almost surely none exist, in which case the
grid suffices, or almost surely at least one exists. In the latter
case compare sides using
\[
 \copyeq{E equivalent to E' if limsup_j sum_(N>=j) a_(j,N) d_N(E symmetric difference E')=0}{
 E\sim E'\quad\Longleftrightarrow\quad
 \limsup_{j\to\infty}\sum_{N\ge j}a_{j,N}d_N(E\mathbin\triangle E')=0.}
\]
This is an equivalence relation preserved by simultaneous complementation
modulo grid lines. The two sides of any spine are inequivalent.

Two disjoint balanced spines, even in different realizations, give
the same unordered pair of classes. Indeed the two sides chosen to
exclude the other spine are disjoint. Each is connected, avoids the
other spine and contains points near its own spine on the side of
the other containing that spine. Their two fractions add in the
limit to one. Each such side is therefore equivalent to the complement
of the other. In one realization the spines are disjoint, giving
exactly two classes among all the balanced sides.

\subsection{Two alternatives for balanced paths}
Name the classes $+,-$ temporarily by a measurable rule at each $x$,
using the first balanced path and one of its sides. Let $c(g,x)$
be the sign recording whether translating by $-g$ preserves or
exchanges the names at $T_gx$. Then
\begin{equation}\label{eq:cocycle}
 \copyeq{c(g+h,x)=c(g,x)c(h,T_g x), desired c(2g,2x)=xi(x)xi(T_g x)}{
 c(g+h,x)=c(g,x)c(h,T_gx),\qquad
 c(2g,2x)=\xi(x)\xi(T_gx)\quad\text{(desired)}.}
\end{equation}
If a measurable sign $\xi$ satisfies the second equation, consider
$a$ for which the component of the origin in $W(2x_a)$ has a
balanced spine. Choose the end keeping the side named $\xi(x_a)$
on the left. For $a'$ as in \eqref{eq:shared} the change of grid origin
is $2g$, whereas the argument of $\xi$ changes by $\rho(g)$. Hence
the sign identity assigns the same end at both points. Unbalanced
spines retain the earlier orientation.
It need not descend to a single assignment on every fibre of doubling.

Compare the two realizations at $x$ and $x+t$ drawn on the same
grid. Coincidence of the unordered pairs of classes is measurable
in $(x,t)$, by comparing the first balanced spine in each. For fixed
$t$ this is an invariant event, hence has probability zero or one.
Let $J$ be the measurable set of $t$ giving probability one.

\smallskip\noindent
\emph{Positive measure of $J$.}
For $t\in J$ the sign $b_t(x)$ comparing the names of the classes
is jointly measurable and satisfies
$c(g,x)c(g,x+t)=b_t(x)b_t(T_gx)$ almost everywhere. On $L^2(K,\C)$
use the commuting unitaries and the integral kernel
\[
 \copyeq{U_g f(x)=c(g,x)f(T_g x), F(x,y)=1_J(y-x)b_(y-x)(x)}{
 U_g f(x)=c(g,x)f(T_gx),\qquad
 F(x,y)=1_J(y-x)b_{y-x}(x),}
\]
taking the kernel zero off the indicated set. By Fubini,
$c(g,x)c(g,y)F(T_gx,T_gy)=F(x,y)$. The corresponding operator $L$
commutes with $U_g$, and its squared Hilbert--Schmidt norm is $\mu(J)>0$.
A positive eigenspace of $LL^*$ is finite-dimensional and invariant.
Simultaneous diagonalization yields a nonzero function $h$ and
a character $\lambda$ of $\Z^2$ with
$c(g,x)h(T_gx)=\lambda(g)h(x)$. By ergodicity normalize $|h|=1$.
Squaring and using the character description after \eqref{eq:compact}
gives, after a constant phase adjustment,
$h(x)^2=\chi(x)$ and $\lambda(g)^2=\chi(\rho(g))$ for a character
$\chi$ of $K$. Thus
\begin{equation}\label{eq:untwist}
 \copyeq{xi(x)=h(2x)/chi(x), xi(T_g x)/xi(x)=c(2g,2x) lambda(g)^2/chi(rho(g))=c(2g,2x)}{
 \xi(x)=\frac{h(2x)}{\chi(x)},\qquad
 \frac{\xi(T_gx)}{\xi(x)}
 =c(2g,2x)\frac{\lambda(g)^2}{\chi(\rho(g))}=c(2g,2x).}
\end{equation}
The function takes values in $\{1,-1\}$ almost everywhere. Substitution
at $2x$ is legitimate by absolute continuity. This gives the desired
choice of ends on the original grid.

\smallskip\noindent
\emph{Zero measure of $J$.}
For almost every $t$, the pairs of classes disagree almost surely and
$kt\notin\rho(\Z^2)$ for all nonzero integers $k$, the latter because
multiplication by $k$ has finite fibres and $\mu$ has no atoms. Fix
such a $t$. Take the conull conditions simultaneously under the
countable translations by $\rho(\Z^2)+\Z t$. Every balanced spine in
$W(x)$ meets \emph{every} balanced spine in $W(x+t)$, since one
disjoint pair would imply agreement of the classes. A grid intersection
includes a common vertex.

In the nearest-neighbour graph on $W(x)\cup W(x+t)$ all these spines
therefore lie in a single infinite component $C(x)$. Its choice is
measurable and covariant under grid translations. Put
$V=\{x:0\in C(x)\}\subset W\cup(W-t)$. The grid vertices of $V$ at
$x$ are precisely $C(x)$. The intersection $C(x)\cap C(x+t)$ contains
all balanced spines from $W(x+t)$, and there is a corresponding
intersection with $C(x-t)$.

We need the following observation about any stationary connected
infinite grid subgraph with a nonempty covariantly marked set.
Almost surely every infinite component after any finite deletion
contains infinitely many marks. Send one unit from each vertex to
the nearest marks in graph distance, equally divided. Expected sending
and receipt at the origin agree by summing over displacements and
translating. Thus nowhere is the receipt infinite, almost surely.
If an infinite component had only finitely many marks, delete them
as well and take an infinite component of the remainder. Shortest
paths to marks must exit through the finite deleted set. Their targets
must be among the finitely many nearest marks of those exit vertices,
which is impossible.

On $V$ allow both grid steps and $\pm t$ whenever the endpoints
belong to $V$. Its orbit picture has levels $C(x+mt)$, $m\in\Z$,
with vertical edges at intersections of consecutive levels. The levels
have no identifications by the choice of $t$. They form a connected
one-ended graph. Indeed after a finite deletion every infinite part
within a level still has infinitely many upward marks by the observation.
Only finitely many vertices of the next level are deleted or in finite
parts, since a finite deletion in a connected locally finite graph
leaves only finitely many parts. Thus each infinite part can proceed
upward to the connected set of intact high levels. Over all levels
the remaining finite parts together are finite, as only finitely many
levels were affected.

Use this graph on $V$ and the unchanged grid on $W\setminus V$, as
a disjoint union. Each old grid component is wholly in or wholly out
of $V$, by the component definition of $C(x)$. Hence
\eqref{eq:shared} retains its paths. All remaining two-ended components
have unbalanced spines. This finishes the verification of
Lemma~\ref{lem:transfer} and proves the asserted sectionwise conclusion
for almost every $t$ in both alternatives.

\subsection{Choosing one displacement for all sections}
A measurable selection is needed because the preceding choices were
made with $b$ fixed. Encode a solution at $(b,t)$ by finitely many
indicators in $L^1(K,\mu)$ indexed by source and target tags and the
indices in \eqref{eq:finite}. Require zero for an invalid index.
For a valid $v$ and $\gamma=v\bmod\Z^d$, require support where the
lattice tags $j,j'$ satisfy
\[
 \copyeq{lift(x)+j+v=lift(x+gamma)+j'}{
 \widetilde x+j+v=\widetilde{x+\gamma}+j'.}
\]
For each source tag their sum must equal its input indicator. For
each target tag the sum of the translated indicators must equal its
target indicator. All equalities are in $L^1$.

These are Borel conditions in a finite product of standard Borel
spaces. Indicators form a closed subset of the separable Banach
space, multiplication on indicators is continuous, and translations
are strongly continuous. Section indicators of Borel sets depend
Borel measurably on parameters by computing distances to a countable
dense family by integration. The set of solvable pairs $(b,t)$ is the projection of this Borel
relation, hence analytic and measurable for the completed product
measure. For almost every $b$ its $t$-section has full $\mu$-measure,
as just proved. Fubini now fixes one $t$ that works for almost every
$b$. This step uses no joint measurability of the sectionwise
choices of spines, coefficients in \eqref{eq:sides} or signs. For this $t$ the Jankov--von Neumann
selection theorem \cite[Theorem~18.1]{Kechris} gives a universally
measurable choice of the $L^1$ tuple in $b$. To obtain joint representatives
take the first member of a fixed countable dense family within
$2^{-n}$, with fixed measurable versions of the family. Successive
differences have summable $L^1$ norms, so there is a pointwise limit
almost everywhere in $(b,x)$. This gives a measurable matching modulo
null sets for one common finite list. Restore all points as in
Section~\ref{sec:transfer}. This proves Theorem~\ref{thm:two}, with
the single added vector $\widetilde t/2$ in the chosen coordinates.

\section{Four initial isometries of the line}\label{sec:fourline}

\begin{theorem}\label{thm:fourline}
For bounded Lebesgue measurable subsets of $\R$, an all-point
equidecomposition using at most four isometries and arbitrary pieces
implies an all-point Lebesgue measurable equidecomposition using
finitely many isometries.
\end{theorem}

\begin{proof}
Compose on the target side with the inverse of one move. If all
moves are now translations, their rank is at most three, giving
$q\le2$ when the group is nontrivial. Apply Theorem~\ref{thm:two}.
Otherwise take one reflection as $x\mapsto-x$ by centring the
coordinates. Replace each other reflection in the generating set by
its product with this one. The translation subgroup has rank at most
two, since the reflection conjugates translations to their inverses.
Rank at most one gives finite components.

In rank two choose a basis $L,\alpha$ with $L>0$ so large that both
sets lie in $(-L/2,L/2)$, adding a large multiple of one basis element
to the other. On the circle $X=\R/L\Z$ the moves are $x\mapsto
\pm x+j\alpha$, $|j|\le D$ for some integer $D\ge1$. Write
$T x=x+\alpha$, $P=A\cup(-A)\cup B\cup(-B)$. For a starting $x$ use
levels $\{T^i x,-T^i x\}$, with left and right tags. Each step from a signed representative at level $i$ lifts to a
step to level $i+j$ or $i-j$. In particular any walk starting at a
given representative lifts with steps bounded by $D$, even if
two levels represent the same point.

If $X\setminus\bigcup_{i=0}^{D-1}T^{-i}P$ has positive measure,
ergodicity and recurrence give runs of $D$ vacant levels arbitrarily
far in both directions almost surely. Components are finite almost
everywhere, since such runs cannot be crossed. If $\overline A$ has
empty interior this case even gives uniformly finite components
everywhere. Indeed $B$ is covered by the initial images of $A$, so
the vacant-run set contains an open arc. Compactness and minimality
give bounded return gaps to it.

Otherwise, in the zero-measure case, the same covering of $B$ shows
that finitely many images of $A$ under the original group cover
almost all the circle. Choose measurably a preimage $p(z)\in A$ by
the first such map, listing the identity first. Choose $\beta$ with
$L,\alpha,\beta$ rationally independent. On the circle take the
auxiliary graph with edges for $T$, rotation by $\beta$, and reflection
at zero. Remove the saturated exceptional null set, including coincidences
between the two signed orbits. Each component consists of two copies
of the square grid with a rung at every corresponding pair, indexing
the second copy by reflection. This graph is one-ended, since outside
a large square in both copies it is connected.

Use $y_a=a$ and $P(z)=\{p(z)\}$ in Lemma~\ref{lem:transfer},
regarding $a$ as its circle coordinate. Then $p(a)=a$, and the finite
list of choices for $p$ gives bounded multiplicities and null-set
preservation in both directions. A shared
neighbour gives a word of bounded length in $T$ and reflection.
The added edges are described on the circle by finitely many
isometries, with only finitely many possible lifts to the bounded
interval. The enlarged group is still virtually abelian. The lemma
and restoration on the saturated null set prove the claim.
\end{proof}

\section{An unoriented path on a set of positive length}\label{sec:digits}

The reverse direction of the threshold needs a compact example on the
line. The obstruction is a path with no measurable direction. Its
edges initially have infinitely many lengths. We will replace each
edge by a finite walk in a fixed list of translations, preserving
enough information to recover a direction from any proposed measurable
solution.

Here is the order of the choices. The path is defined for general
digit sets. Sections~\ref{sec:carries} and~\ref{sec:sieve} describe
how to recognize neighbouring edges and impose conditions on the
radices. Section~\ref{sec:holes} chooses the radices and digit sets
simultaneously, independently of any proposed replacement. Only then
do we fix the widths by a limit in \eqref{eq:width}. In the second
construction we next fix the parameter $\theta$ of
\eqref{eq:slope}. Sections~\ref{sec:tags} and~\ref{sec:isolate} put
all the resulting types of walks into one pair of compact sets.
A competing list will select a layer of that pair without changing
any of these data.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
 & Lag four & Lag six\\
\midrule
Widths used for final steps & $w_0,\ldots,w_3$ &
 $w_0,\ldots,w_5$ and their $\theta$-multiples\\
Scale of a layer & product $P$ & $1+z\theta$\\
Control of displacements & modular obstruction & separation by $\theta$\\
Maps excluded & invertible affine & real analytic diffeomorphisms\\
Initial translations on the line & five & at most thirteen\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The path and its incidence problem}
Let $K\ge1$ and let $D_i$ for $i\ge K$ be finite ordered sets of
nonnegative integers of even sizes $M_i\ge2$, with first digit $0$
and last digit $a_i$. Use the independent uniform probability on
$X_K=\prod_{i\ge K}D_i$. On prefixes through place $n$ order the words
by a path $P_n$. Start with $D_K$ in increasing order. For each value
of digit $n+1$ in increasing order take a copy of $P_n$, alternately
forward and backward, starting forward. Join consecutive copies at
the equal lower prefix. For example, two binary places give
$(0,0),(1,0),(1,1),(0,1)$. The initial endpoint is all zero, the
other endpoint has only digit $n$ nonzero, with value $a_n$.

For every tail put these edges on the corresponding prefixes and take
their increasing union as undirected graphs. Components are the classes
of eventual equality. There are no cycles since any finite cycle would
be seen in a finite path. Only the all-zero vertex has degree one,
as any other vertex becomes interior after passing its first nonzero
place. Thus there is one ray and all other components are double rays.
An edge of place $h$ changes only that digit to an adjacent allowed
value. For $h>K$ all digits below $h-1$ vanish at both ends and digit
$h-1$ is $0$ or $a_{h-1}$. Every vertex has a place-$K$ edge, hence at
most one edge of higher place. Colour the place-$K$ edges by parity
of the index of the smaller digit, starting at zero, and all others
with a third colour. Each colour is a matching.

Subdivide every edge by a midpoint, by which we mean a label for the
edge. Give the midpoints the measure obtained by transporting the
measure of the larger endpoints separately for each colour. Swapping
the two endpoints is a countable union of measure-preserving prefix
changes. Hence the total midpoint measure is one, by counting incidences
and using degree two almost everywhere.

\begin{lemma}\label{lem:digits}
There is a bijection from vertices to incident midpoints. Even after
adding identical families of common copies on the two sides at vertices
or midpoints, there is no measurable measure-preserving bijection
modulo null sets within components with finite mean distance in the
subdivided graph. Common copies may be countably many copies of
measurable subsets with finite total measure.
\end{lemma}

\begin{proof}
Direct the ray away from its endpoint, choose a direction on each
double ray, and send each vertex to the midpoint ahead.

Conversely, send a unit of flow along the unique simple path for
each proposed pair, regarding copies as placed at their base points.
Write $N(x,e)$ for the signed net count from vertex $x$ toward
midpoint $e$. These are measurable finite integers almost everywhere.
Indeed the paths split into countably many types according to the
copies and finite prefix operations. Each step transfers the restricted
measure to the measure at the corresponding base position. Integrating
the unsigned crossing counts, once per incidence, gives the integral
of the distance. We may discard the saturation of the exceptions
under the countably many prefix changes, including the single
one-ended component.

At a vertex and at an edge $e=xy$, respectively, balance gives
\begin{equation}\label{eq:integerpath}
 \copyeq{sum_(e incident to x) N(x,e)=1, N(x,e)+N(y,e)=1}{
 \sum_{e\ni x}N(x,e)=1,\qquad N(x,e)+N(y,e)=1.}
\end{equation}
Indeed a path contributes $+1$ at its source and $-1$ at its
target, with zero contribution at every interior point. At each
base point the common copies cancel individually in this balance.
Two integers summing to one have exactly
one positive member. Direct each edge from the endpoint with positive
count. Each vertex has one incoming and one outgoing edge, measurably.

Consequently the direction on each $P_n$ has a sign $\epsilon_n$
depending only on the tail after $n$. With $j_{n+1}$ the zero-based
index of the next digit,
\begin{equation}\label{eq:sign}
 \copyeq{epsilon_n=(-1)^(j_(n+1)) epsilon_(n+1), E(epsilon_K | digits K through n)=0}{
 \epsilon_n=(-1)^{j_{n+1}}\epsilon_{n+1},\qquad
 \E(\epsilon_K\mid\text{digits }K,\ldots,n)=0.}
\end{equation}
Indeed every interior vertex of $P_n$ has one incoming and one
outgoing edge, so the entire finite path is directed consistently.
Its sign can be read on its first edge for the given tail. The next
digit has fair parity independent of $\epsilon_{n+1}$, giving
$\E\epsilon_n=0$ for each $n$. Iteration writes $\epsilon_K$ as a
prefix sign times $\epsilon_n$, which is independent of that prefix.
This proves the conditional expectation in \eqref{eq:sign}. The
finite-prefix functions are dense in the product $L^2$, whereas
$\epsilon_K$ is orthogonal to all of them and has norm one.
\end{proof}

\subsection{Two recurrences and their common features}
Use a lag $d_0\in\{4,6\}$. The first lag will give the sharp number
of initial translations, the second a larger class of forbidden
replacement maps. For integers $m_i\ge10^4(i+1)^2$, $i\ge1$, take
positive widths $w_i$ with
\begin{equation}\label{eq:width}
 \copyeq{w_0=1, w_i=m_(i+1) w_(i+1)+w_(i+d_0), m_(i+1)<=w_i/w_(i+1)<=m_(i+1)+1}{
 w_0=1,\quad w_i=m_{i+1}w_{i+1}+w_{i+d_0},\quad
 m_{i+1}\le w_i/w_{i+1}\le m_{i+1}+1.}
\end{equation}
Take a last value one with zeros beyond, compute backwards, normalize
at zero and pass to a diagonal limit. The displayed bounds keep every
fixed limit positive. All $w_i$ belong to
$\Gamma_0=\sum_{i=0}^{d_0-1}\Z w_i$.

There are infinitely many widely separated exceptional pairs of consecutive
indices, specified in Section~\ref{sec:holes}. At ordinary indices
$m_i\le2\cdot10^4(i+1)^2$. Between pairs leave more than $5000$
ordinary places and extend these runs as far as necessary. In particular
there are arbitrarily late ordinary $n$ with
\begin{equation}\label{eq:recovery}
 \copyeq{sum_(exceptional i<=n) log(m_i+3)<=n}{
 \sum_{\substack{i\le n\\ i\ \mathrm{exceptional}}}\log(m_i+3)\le n.}
\end{equation}
Extra requirements on ordinary runs will involve only fixed finite
blocks at a time.

Take even-sized sets of digits
\begin{equation}\label{eq:digits}
 \copyeq{{0,m_i-20} subset of D_i subset of {0,...,m_i-20}, M_i=|D_i|>=m_i(1-(i+1)^(-2))}{
 \{0,m_i-20\}\subseteq D_i\subseteq\{0,\ldots,m_i-20\},\qquad
 M_i=|D_i|\ge m_i(1-(i+1)^{-2}).}
\end{equation}
They will be chosen simultaneously for all starting places. The set
\begin{equation}\label{eq:length}
 \copyeq{C_K={sum_(i>=K) d_i w_i : d_i in D_i}, length(C_K)=lim_n w_n product_(i=K)^n M_i > 0}{
 C_K=\left\{\sum_{i\ge K} d_iw_i:d_i\in D_i\right\},\qquad
 |C_K|=\lim_{n\to\infty}w_n\prod_{i=K}^n M_i>0}
\end{equation}
is compact. Indeed start with $[0,w_{K-1}]$. At each prefix through
$n$ put a closed interval
of length $w_n$ starting there. Sibling intervals have disjoint interiors
and lie inside the parent, leaving space at its right end. Their decreasing
limit gives the length formula, positive by \eqref{eq:width},
\eqref{eq:digits} and $\sum 1/m_i<\infty$. The tail after $n$ is
strictly less than $w_n$. Thus the representation is unique and equal
lengths for equal-depth cylinders give precisely the product law after
normalization. The right-hand gap in every prefix interval also
shows that $C_K$ is nowhere dense.

\subsection{Marks and short steps}
A mark starting at $j\ge0$ has coefficients $(-1,l)$ in positions
$j,j+1$, $0\le l<m_{j+1}$. Let $F$ be the set of sums in weights
$w_i$ of any finite or infinite list of marks, including the empty
list, with start positions at least $d_0-1$ apart. It is compact
by the uniform tail bound $\sum_{i>n}m_iw_i\le2w_n$.

Split every edge changing digit $h$ into unit digit steps, retaining
also the skipped digits between successive allowed values. Each
point at a skipped digit identifies a unique original edge by the
neighbouring allowed values and the other digits. Write $-h$ for
a step $-w_h$, and $+h$ for its reverse. To reduce all step indices
to $H,\ldots,H+d_0-1$ for $0\le H<K$, repeatedly use
\begin{equation}\label{eq:expand}
 \copyeq{step -h becomes (-j) followed by m_(j+1) steps +(j+1), j=h-d_0>=H}{
 -h\ \longmapsto\ (-j)\,(+(j+1))^{m_{j+1}},\qquad j=h-d_0\ge H,}
\end{equation}
reversing and negating for the opposite direction. This is finite
for each step and exact by \eqref{eq:width}. Call the resulting
positions principal positions at level $H$.

All intermediate positions have a representation by one endpoint
of the unit digit step plus disjoint marks starting at indices $\ge H$.
Indeed if the larger location of a step is $x$, the new internal
positions are $x-w_j+l w_{j+1}$. Retain the old representations at
both ends. Inductively, for a step at index $h'$ still to be expanded,
both endpoint representations vanish below $h'-1$.
The next mark ends at $h'-d_0+1<h'-1$ and its start is at least
$d_0-1$ places before any existing start. Thus it overwrites no
digit. In particular the largest mark start $j$ in a representation
from an original unit step at $h$ satisfies
\begin{equation}\label{eq:highest}
 \copyeq{j=h-d_0 and based at the larger endpoint, or j<=h-2d_0+1}{
 j=h-d_0\ \text{with the larger endpoint as base},\qquad
 \text{or}\qquad j\le h-2d_0+1.}
\end{equation}
If the first mark is absent the next step index is at most $h-d_0+1$,
which gives the second bound. A vertex alone can always be recorded
with no marks.

\section{Carries and recovery of the original edge}\label{sec:carries}

We must recognize proximity in the abstract path from an equality
of real displacements. Euclidean proximity alone gives no such
information.

\subsection{Two finite tests}
Set $m_0=0$. Call a string sparse if every three consecutive entries
include zero. We specify ordinary radices so that a sparse solution
on a tail of
\begin{equation}\label{eq:hom}
 \copyeq{c_i=m_i c_(i-1)+c_(i-d_0) mod r}{
 c_i=m_i c_{i-1}+c_{i-d_0}\pmod r}
\end{equation}
is eventually zero for each integer $r\ge2$. The update on $d_0$
consecutive entries is invertible even when $m_i$ vanishes modulo $r$.

For lag four we require a local test as well. Divide each sufficiently
late ordinary run from its beginning into blocks of forty, leaving
a possible shorter final block. In each full block take pairwise
coprime radices. The choices $1+40!(h+s)$, $0\le s<40$, fit the
ordinary bounds with a suitable common integer $h$ once the run
starts sufficiently late. A common prime would divide $40!$.
On any field with $m_i\ne0$, record the last four entries, oldest
first, by zero and nonzero bits. If exactly one of the outer bits is
one, the appended bit is one. If both are zero it is zero, and if
both are one allow either bit. The nonzero sparse states and their possible sparse successors are
listed below. Each successor precedes its parent.
\begin{center}
\begin{tabular}{cc@{\qquad\qquad}cc}
\toprule
State & Successors & State & Successors\\
\midrule
0011 & none & 1100 & 1001\\
0001 & 0011 & 0110 & 1100\\
1000 & 0001 & 1011 & 0110\\
0100 & 1000 & 0101 & 1011\\
0010 & 0100 & 1010 & 0101\\
1001 & 0010, 0011 & 1101 & 1010, 1011\\
\bottomrule
\end{tabular}
\end{center}
Read down the left pair of columns first. Thus thirteen consecutive
updates with nonzero coefficients force the zero state. Modulo any
prime at most one radix in a full block vanishes, so the test applies
and invertibility propagates zero throughout a homogeneous interval
containing the block. For composite $r$, work modulo one prime divisor,
divide by it on a tail and repeat for the remaining factors.

For lag six one may instead prescribe short blocks modulo each $r$,
repeating every modulus arbitrarily late. Such prescriptions fit
the ordinary bounds by starting far enough out. View the six entries
as a circular buffer, updating the oldest cell by adding $m_i$ times
the preceding cell. For three successive cells $x,y,z$ starting at
the oldest, try each $(a,b)\in\{0,1\}^2$. In a first turn use multipliers
$a,b$ at the second and third cells and zero elsewhere. This outputs
$x,y+ax,z+b(y+ax)$ in succession. In two further turns undo the third
change first, then the second, using only $-b$, then only $-a$, at
those cells. The state returns exactly. After all four trials advance
one cell with multiplier zero, and repeat at each of the six starts.
If $x\ne0$ then one $a$ makes the second output nonzero and one $b$
then makes the third nonzero. Thus the $6(12\cdot6+1)=438$ updates
detect every nonzero state over $\Z/r\Z$. After the $j$th exceptional
pair insert the blocks for $2\le r\le j$ before ending the next
ordinary run.

\subsection{Clearing denominators}
For integral coefficients with $\sum_i A_iw_i=0$ in an absolutely
convergent series put $c_i=0$ for $i<0$. Successive elimination by
\eqref{eq:width} gives
\begin{equation}\label{eq:carry}
 \copyeq{c_i=A_i+m_i c_(i-1)+c_(i-d_0), c_i w_i + sum_(h=1)^(d_0-1) c_(i+h-d_0) w_(i+h) = -sum_(h>=1) A_(i+h) w_(i+h)}{
 \begin{aligned}
 c_i&=A_i+m_i c_{i-1}+c_{i-d_0},\\
 c_i w_i+\sum_{h=1}^{d_0-1}c_{i+h-d_0}w_{i+h}
       &=-\sum_{h\ge1}A_{i+h}w_{i+h}.
 \end{aligned}}
\end{equation}
In fact after removing indices below $i$ the only corrections beyond
$i$ come from the delayed term at each of the last $d_0-1$ eliminations.

\begin{lemma}\label{lem:denominator}
For either lag, $(F-F)\cap\operatorname{span}_{\Q}\Gamma_0\subseteq
\Gamma_0$.
\end{lemma}
\begin{proof}
Use $A_i=r(x_i-y_i)-b_i$, where $x,y$ are mark strings, $r$ is a positive
integer and $b$ is finitely supported. Beyond its support,
$|x_i-y_i|\le m_i$ and
\begin{equation}\label{eq:carrybound}
 \copyeq{|c_i|<=r+(2/m_(i+1))(r+max_(i-d_0<h<i)|c_h|)}{
 |c_i|\le r+\frac{2}{m_{i+1}}\left(r+
             \max_{i-d_0<h<i}|c_h|\right).}
\end{equation}
This follows from $m_jw_j\le w_{j-1}$ and
$\sum_{h\ge1}w_{i+h}\le2w_i/m_{i+1}$. First bound the carries by
the larger of the preceding maximum and $2r$, then use integrality
and $m_i\to\infty$ to get $|c_i|\le r$ eventually. If $c_i$ is nonzero, solve the first
line of \eqref{eq:carry} at $i+1$ for $A_{i+1}$. The reverse triangle
inequality gives $|A_{i+1}|\ge m_{i+1}-2r$. Without a mark starting
at $i$, both entries at $i+1$ belong to $\{-1,0\}$, so the bound
would be impossible for large $i$. Among three consecutive positions each of the two strings can
supply at most one start. Thus the carries are sparse. They satisfy
\eqref{eq:hom} on the tail, so $r$ divides every sufficiently late
carry, trivially also when $r=1$. Divide the second line of \eqref{eq:carry} at such an index
by $r$. The tail difference lies in $\Gamma_0$, as does the prefix.
\end{proof}

\subsection{Recognition at a prescribed displacement}
We use the word \emph{base} for the endpoint of the original unit
step in a marked representation. Its unmarked digits include the
possible skipped digit. A principal position is associated to the
original path edge being expanded, or to a singleton if it is just
an original vertex.

\begin{lemma}\label{lem:recover}
Fix $t\in\Gamma_0$. For all sufficiently large $K$, two principal
positions with difference $t$ come from edges having a common vertex,
or from the same edge. Singletons are allowed with the same incidence
interpretation. The conclusion is uniform in the stopping level $H<K$.
\end{lemma}

\begin{proof}
Write $t=\sum b_iw_i$ with finite integral support. Use
\eqref{eq:carry} with $A_i=x_i-y_i-b_i$ for the two representations.
Pad each base by zeros below $K$. For $i\ge1$ all entries, marked
or not, lie in $[-1,m_i-1]$.
By the estimate leading to \eqref{eq:carrybound}, the bound $|c_i|\le1$ holds past an index
depending only on $t$ and the radices, since the finitely many
earlier coefficients have fixed bounds. Work beyond this index
and the support of $b$, taking $K$ at least $3d_0$ places farther.
If $c_i=-1$, the next difference $x_{i+1}-y_{i+1}$ is at least
$m_{i+1}-2$, forcing a mark of $x$ at $i$, since ordinary and skipped
digits stop at $m_{i+1}-20$. For $c_i=1$ the mark is in $y$.

If there are no marks the digits agree from $K$ on. Otherwise let $j$
be the largest mark start across both strings and put
$B=\max(K,j+2)$. For $i\ge B$ there are no starts at $i-1,i$, so
\begin{equation}\label{eq:align}
 \copyeq{x_i-y_i=-c_(i-d_0) for i>=B}{
 x_i-y_i=-c_{i-d_0}\qquad(i\ge B).}
\end{equation}
A nonzero difference in \eqref{eq:align} requires a start at
$i-d_0$. All such starts lie in $[j+2-d_0,j]$, an interval of
$d_0-1$ integer positions. Each string contributes at most one,
necessarily its last. If the difference is one, $x$ has a mark at $i-d_0$
and $x_i\ge1$. This mark is the largest in $x$. The second alternative
in \eqref{eq:highest} would put its original step at $h\ge i+d_0-1$,
forcing $x_i=0$. Therefore $h=i$ and we are using the larger endpoint.
Replace it by the smaller one. For difference $-1$ do this in $y$.
Each change moves to the other endpoint of the same unit step
and changes just that digit. Each base is changed at most once,
aligning all digits from $B$ on.

It remains to align the base digits below $B$. Suppose $B>K$,
so $j\ge K-1$, and interchange the strings if necessary so that $x$
starts a mark at $j$. Its base has step index
at least $j+d_0$, so its digits $K,\ldots,j+1$ vanish. The same
holds for $y$ if its step index is at least $j+3$. In the other case,
including a singleton, every mark in $y$ starts at most at
$j+2-d_0\le j-2$. Thus $y_j,y_{j+1}$ are nonnegative unmarked digits,
and $c_{j-1}=c_{j+1}=0$. The mark in $x$ gives
\begin{equation}\label{eq:boundary}
 \copyeq{c_j=-1-y_j+c_(j-d_0), 0=l-y_(j+1)+m_(j+1)c_j+c_(j+1-d_0), 0<=l<m_(j+1)}{
 \begin{aligned}
 c_j&=-1-y_j+c_{j-d_0},\\
 0&=l-y_{j+1}+m_{j+1}c_j+c_{j+1-d_0},\qquad 0\le l<m_{j+1}.
 \end{aligned}}
\end{equation}
A positive $c_j$ is impossible. If $c_j=0$ we need $y_j=0$ and
a mark in $y$ at $j-d_0$. If $c_j=-1$ we need $y_{j+1}=0$ and
a mark in $y$ at $j+1-d_0$. In either case this is its largest mark
by the gap condition and the upper bound $j+2-d_0$. By
\eqref{eq:highest} the step must then be at $j$ or $j+1$, respectively,
with the larger endpoint in use. Its changed digit must be positive,
contradicting the required zero. This also covers $j=K-1$, since a
step at $K-1$ itself is impossible. Thus the bases can be aligned everywhere. A common skipped point
identifies just one original edge, and an allowed point is a common
vertex. This proves the assertion.
\end{proof}

\section{Making an arbitrary finite list local}\label{sec:sieve}

A competitor may choose translations outside our group. In this section
we produce countably many choices of scale, or \emph{types}, from which
one can be selected after seeing any finite list. Each type works for
all sufficiently late starting digits $K$. All the types will occur
in the final pair, using a single finite set of moves.

\subsection{Lag four and a small modulus}
For lag four we will ensure
\begin{equation}\label{eq:logsize}
 \copyeq{log(m_i+3)=O(i log^3(i+2))}{
 \log(m_i+3)=O(i\log^3(i+2)).}
\end{equation}
Expand any $t\in\R$ by successively subtracting the nearest integer
multiple of $w_i$ from the remainder. This gives $t=\sum b_iw_i$
with $|b_i|\le m_i/2+1\le0.501m_i$ for $i\ge1$. If $t\notin\Gamma_0$,
infinitely many $b_k$ are nonzero.

\begin{lemma}\label{lem:mod}
For any sufficiently late $k$ with $b_k\ne0$ there is an integer
$2\le q\le C k\log^3 k$ for which
\begin{equation}\label{eq:mod}
 \copyeq{c_i = m_i c_(i-1)+c_(i-4)-b_i mod q, k-1000<=i<=k+1000}{
 c_i=m_i c_{i-1}+c_{i-4}-b_i\pmod q,\qquad
 k-1000\le i\le k+1000}
\end{equation}
has no sparse solution on the $2005$ entries including the initial
four. The constant is independent of $t$.
\end{lemma}

\begin{proof}
First impose equalities over $\Q$. A sparse solution must be integral.
Otherwise multiply by the least common denominator and reduce modulo
a prime divisor of it. The interval contains a full ordinary block of
forty. The homogeneous test of Section~\ref{sec:carries} forces all
scaled entries to vanish modulo this prime, contradicting minimality.

On each side of $k$ among the thousand indices there is an ordinary
run of length at least $350$, since at most one exceptional pair meets
the whole window. On thirteen consecutive ordinary updates take the
seventeen variables and impose also the zero coordinates of the putative
solution. A vector in the kernel of this system with zero right side still
vanishes at the prescribed coordinates, hence is sparse. The table
forces it to vanish identically.
A nonsingular integral subsystem of order seventeen and Cramer's
rule give $|c_i|\le C_0 k^{34}$ throughout each run, since entries
and right sides are $O(k^2)$ and the nonzero denominator determinant has modulus at
least one. Every position of either ordinary run is covered by such
a window. Solving the update backwards gives
\begin{equation}\label{eq:shrink}
 \copyeq{|c_i|<=0.501+(|c_(i+1)|+|c_(i-3)|)/m_(i+1)}{
 |c_i|\le0.501+\frac{|c_{i+1}|+|c_{i-3}|}{m_{i+1}}.}
\end{equation}
Trimming three positions at each end changes the bound $B$ to
$0.501+O(k^{-2})B$. After thirty trims the remaining bound is below
one, so both cores are zero. Apply \eqref{eq:shrink} at a maximum
of the absolute values between these two zero intervals, which are
long enough to supply the boundary values. The maximum is again
less than one. The update at $k$ contradicts $b_k\ne0$.

Now prescribe any pattern of zeros guaranteeing sparsity. The rational
system is inconsistent. If its coefficient rank is $h$, select a
nonzero augmented minor of order $h+1$. A solution modulo $q$ forces
this minor to vanish modulo $q$, even for composite $q$, by replacing
the last column with a combination of coefficient columns. Take the
product $D_*$ of the absolute minors, one per pattern. The number
of patterns and the orders are bounded by absolute constants, so
$\log D_*=O(k\log^3 k)$ by \eqref{eq:logsize}. Some $q$ of the stated
size does not divide $D_*$. Indeed the least common multiple of
$1,\ldots,N$ is at least $2^N/(N+1)$, since it is divisible by each
$\binom Nj$ by the prime-power floor formula. This excludes every
pattern at once.
\end{proof}

\subsection{Changing integer scales during a walk}
A type for lag four is a finite list of indices $H\ge10$ spaced at
least $4000$ apart and associated integers $q_H\ge2$, subject to
\begin{equation}\label{eq:table}
 \copyeq{P_i=product_(H<=i) q_H <= (i+2)^(3/2), P=final product}{
 P_i=\prod_{H\le i}q_H\le(i+2)^{3/2},\qquad P=\lim_i P_i .}
\end{equation}
Allow the empty type. Take $K$ at least ten beyond the last index.
Scale $C_K$ by $P$. Apply \eqref{eq:expand} with this scale down to
the largest $H$, obtaining steps of indices $H$ to $H+3$. Split
each into $q_H$ equal steps at scale $P/q_H$. Reduce to the next lower
index in the list, split again, and continue to indices $0,1,2,3$
at scale one. With no switches just reduce directly to level zero.
Every final step is in $\{\pm w_i:0\le i<4\}$.

There are two useful descriptions of a position on such a walk.
\begin{enumerate}[label=\textup{(\alph*)}]
\item It consists of $P$ times a unit-step endpoint, plus marks
$P_j(-w_j+l w_{j+1})$ with the same start gaps as before, plus at
most one correction per switch, of the form
\begin{equation}\label{eq:adjust}
 \copyeq{-a_H P_(H-1) w_(h_H), H<=h_H<=H+3, 0<=a_H<=q_H}{
 -a_H P_{H-1} w_{h_H},\qquad H\le h_H\le H+3,\quad
 0\le a_H\le q_H.}
\end{equation}
Indeed a split creates positions by subtracting smaller steps from
the larger endpoint and keeps the earlier endpoint representations.
A new mark at $j$ is created at scale $P_j$, since the expanded
index is $j+4$ and the preceding stopping band has width four.
Ignoring corrections, the induction on unused lower indices from
Section~\ref{sec:digits} still holds. Corrections may overlap marks.
\item For this fixed type each position is
\begin{equation}\label{eq:affpos}
 \copyeq{P x + nu, nu in B_type subset of Gamma_0, B_type finite}{
 P x+\nu,\qquad \nu\in B_{\rm type}\subset\Gamma_0,}
\end{equation}
where $x$ is a principal position at the highest stop, read at
scale one, and $B_{\rm type}$ is finite, independent of $K$.
After that stop the four step types have fixed finite expansions.
Use one endpoint at the stop and the relative offset within the
expansion. For the empty list take level zero and $\nu=0$.
\end{enumerate}

\begin{proposition}\label{prop:fourlocal}
For any finite list of real displacements there is a type for which,
at every sufficiently large $K$, positions differing by a listed
displacement belong to the same or incident original edges, with
singletons allowed as in Lemma~\ref{lem:recover}. For displacement
zero every fixed type works.
\end{proposition}

\begin{proof}
For each $t\notin\Gamma_0$ on the list select in turn a late $k$
as in Lemma~\ref{lem:mod} and switch at $H=k-1100$ with $q_H=q$
from that lemma. These choices can be spaced as required and obey
\eqref{eq:table} because $k\log^3 k=o(k^{3/2})$ and the preceding
product is fixed.

Suppose two positions in description (a), with coefficient strings
$x,y$, differ by $t$. In \eqref{eq:carry} use $A_i=x_i-y_i-b_i$.
Uniformly in subsequent switches and in $K$ we have for $i\ge1$
\begin{equation}\label{eq:polycarry}
 \copyeq{|A_i|<=6(i+2)^(3/2)m_i, |c_i|<=C_t(i+3)^(3/2)}{
 |A_i|\le6(i+2)^{3/2}m_i,\qquad |c_i|\le C_t(i+3)^{3/2}.}
\end{equation}
Indeed original digits occur only where $P_i=P$. A correction at
$i$ has coefficient bounded by $P_i$. For the second bound use
$|c_0|\le2+|b_0|$ and
$\sum_{h\ge1}(i+h+2)^{3/2}m_{i+h}w_{i+h}
\le 2(i+3)^{3/2}w_i$, by the rapid width decrease. In the second
line of \eqref{eq:carry} the preceding carries cost at most
$2/m_{i+1}$ times their local maximum after division by $w_i$.
Induction proves \eqref{eq:polycarry}, for instance with
$C_t=24+|b_0|$. This constant can be fixed before choosing even
the first switch.

Take $K$ beyond the windows. At $k-1004\le i\le k+1000$ a nonzero
$c_i$ requires $|A_{i+1}|\ge m_{i+1}-O_t(i^{3/2})$. Without a mark
starting at $i$ in either string the bound is instead
$0.501m_{i+1}+2(i+3)^{3/2}$, since there are neither corrections nor
base digits here. This is impossible for sufficiently late $k$,
chosen using only $t$ and the uniform bounds. The carries are sparse.
All mark coefficients in the update window are divisible by $q_H$.
This gives exactly the forbidden solution of \eqref{eq:mod}.

For $t\in\Gamma_0$ use (b). There are only finitely many values of
$t'=(t-\nu+\nu')/P$ to test. Any one persisting for arbitrarily large
$K$ lies in $F-F$ by compactness, since the unscaled bases are in
$[0,w_{K-1}]$. Lemma~\ref{lem:denominator} gives $t'\in\Gamma_0$.
Now Lemma~\ref{lem:recover} applies to the two principal positions.
This part uses no special choice of switches.
\end{proof}

\subsection{Lag six and a second set of widths}
For lag six we will need much larger exceptional radices. We give a
different argument which imposes no growth bound on them. For a bounded
set $Y$ on the line let $N_\delta(Y)$ be its covering number by intervals
of length $\delta$. Along the subsequence \eqref{eq:recovery},
\begin{equation}\label{eq:cover6}
 \copyeq{N_delta(F)<=delta^(-0.21) at delta=w_n on the recovery subsequence}{
 N_\delta(F)\le\delta^{-0.21},\qquad \delta=w_n,}
\end{equation}
for all sufficiently large such $n$. There are at most $2^{n+1}$ choices
of starts and at most $1+n/5$ free mark digits. The ordinary choices
per digit are bounded by $2\cdot10^4(n+1)^2$, the product of exceptional
choices by $e^n$, and the tail has size at most $2w_n$. Compare logarithms
with $\log(1/w_n)\ge2n\log n-O(n)$. Thus any locally Lipschitz
real-valued image of $F^4$ on an open domain is null, by using countably
many bounded Lipschitz patches and $4\cdot0.21<1$.

Choose $1<\theta<2$ so that for every four members of $F$, whenever
$a,b$ are integer combinations of these same four values plus elements
of $\Gamma_0$, we have
\begin{equation}\label{eq:slope}
 \copyeq{a+theta b=0 implies a=b=0}{
 a+\theta b=0\quad\Longrightarrow\quad a=b=0.}
\end{equation}
Exclude the countably many null images $-a/b$ on the domains $b\ne0$.
Put $\Gamma=\Gamma_0+\theta\Gamma_0$, $\lambda_z=1+z\theta$ and
$Z_z=\Gamma+\lambda_z(F-F)$ for integers $z\ge1$. Then
\begin{equation}\label{eq:intersection}
 \copyeq{Z_z intersect Z_(z') subset of Gamma for z!=z', (Gamma/lambda_z) intersect (F-F) subset of Gamma_0}{
 Z_z\cap Z_{z'}\subseteq\Gamma\ (z\ne z'),\qquad
 (\Gamma/\lambda_z)\cap(F-F)\subseteq\Gamma_0 .}
\end{equation}
Indeed if $\lambda_z u-\lambda_{z'}v=a+\theta b$ with $u,v\in F-F$
and $a,b\in\Gamma_0$, then $u-v=a$ and $zu-z'v=b$. For distinct
indices this puts $u$ in the rational span of $\Gamma_0$, hence
in $\Gamma_0$ by Lemma~\ref{lem:denominator}. The second assertion
follows directly from \eqref{eq:slope}.

Type $z$ uses scale $\lambda_z$. Choose $H_z\to\infty$ so that
$(1+z)w_{H_z-1}<1/(100z)$ and take $K>H_z+6$. Stop first at
$H_z,\ldots,H_z+5$. For each remaining step $-\lambda_z w_i$ use
the ordinary reduction of $-w_i$ to level zero once, followed by $z$
copies of that reduction scaled by $\theta$. For both directions measure
offsets from the larger endpoint of the stopped step, reversing
the word for the other sign. The final steps use only $\pm w_i$ and $\pm\theta w_i$,
$0\le i<6$. As in \eqref{eq:affpos} every position can be written
$\lambda_z x+\nu$ with $x$ a principal position at level $H_z$
and $\nu$ in a fixed finite $B_z\subset\Gamma$, including zero.

\begin{proposition}\label{prop:sixlocal}
The conclusion of Proposition~\ref{prop:fourlocal} holds for lag six
with every type outside a finite set depending on the displacements.
For zero every type works.
\end{proposition}
\begin{proof}
If a displacement $t$ persists at arbitrarily large $K$ for fixed $z$,
pass to fixed offsets. Then $(t-\nu+\nu')/\lambda_z\in F-F$ by
compactness. In particular $t\in Z_z$. By \eqref{eq:intersection} a
displacement outside $\Gamma$ rules out at most one type from use.
For $t\in\Gamma$ the displayed quotient lies in $\Gamma_0$, and
Lemma~\ref{lem:recover} finishes the proof.
\end{proof}

\section{Gaps shared by all replacement maps}\label{sec:holes}

We now choose the exceptional radices and the digit sets.
At ordinary places omit at most one extra interior digit to obtain
even cardinality in \eqref{eq:digits}. In each case we extend the
ordinary runs to meet \eqref{eq:recovery} and all block requirements.
None of the following prescriptions uses the competing maps as input.

\subsection{An arithmetic construction for lag four}
Let $F_*$ consist of the mark and correction sums in description
(a) of Section~\ref{sec:sieve}, without base digits. Allow infinite
switch lists obeying \eqref{eq:table}, and allow all mark and correction
choices independently subject to their stated restrictions. This is
a compact set. Each coordinate has finitely many possibilities, the
constraints are closed on the sequence space, and the tail past $n$
is uniformly $O((n+3)^{3/2}w_n)$ by the estimate in
\eqref{eq:polycarry}. Along \eqref{eq:recovery} we have
\begin{equation}\label{eq:cover4}
 \copyeq{N_delta(F_*) <= delta^(-0.35) for delta=w_n on the recovery subsequence}{
 N_\delta(F_*)\le\delta^{-0.35},\qquad \delta=w_n}
\end{equation}
eventually. Switches up to $n$ number $O(\log n)$ and their positions,
multipliers and corrections have together $\exp(O(\log^2 n))$ choices.
There are at most $2^{n+1}$ choices of starts, at most $1+n/3$
free mark digits, and the same ordinary and exceptional product bounds
as in \eqref{eq:cover6}. The tail costs only polynomially many intervals
of length $w_n$. This proves \eqref{eq:cover4} since $1/3<0.35$.
In particular every fixed two-term real linear combination of $F_*$
is null.

We use the quadratic progression construction of Green and Ruzsa
\cite[Section~5]{GR}, taking a neighbourhood of its residues and
retaining both endpoints of the digit range.

\begin{lemma}\label{lem:arithmetic}
For every sufficiently large integer $B$ one can choose $M>B^{60}$
with $\log M=O(\log B\log\log B)$ and an even-sized digit set
$D\subseteq\{0,\ldots,M^2-20\}$ containing both endpoints, of size
at least $M^2(1-B^{-10})$, such that for every real $\alpha$ there
is $\theta_0\in\T$ with
\begin{equation}\label{eq:kakeya}
 \copyeq{distance mod 1 of theta_0+l alpha-d/M^2 from 0 > 2B/M for integers |l|<=B and d in D}{
 \|\theta_0+l\alpha-d/M^2\|_{\T}>2B/M
 \qquad (l\in\Z,\ |l|\le B,\ d\in D).}
\end{equation}
\end{lemma}
\begin{proof}
Take the product $M$ of the first $L=\lceil60\log B\rceil$ odd
primes. There are at least $L$ such primes below $L^2$ for large $L$,
by comparing the least common multiple bound in Lemma~\ref{lem:mod}
with $N^{\pi(N)}$, where $\pi(N)$ counts primes. This gives the
two size bounds. For
$E=\{a^2+la\bmod M:a\in\Z/M\Z,\ |l|\le B\}$
completion of the square at each prime and the Chinese remainder
theorem give
\[
 \copyeq{|E| <= (2B+1) product_(p divides M) (p+1)/2 <= (2B+1) M (2/3)^L}{
 |E|\le(2B+1)\prod_{p\mid M}\frac{p+1}{2}
          \le(2B+1)M(2/3)^L.}
\]
Except for the endpoints discard every digit with $d/M^2$ at circle
distance at most $4B^3/M$ from some $e/M$, $e\in E$. The lost
fraction, including the nineteen omitted high digits and possibly
one more to adjust parity, is at most
$(2B+1)(2/3)^L(8B^3+2/M)+20/M^2<B^{-10}$.

Round $M\alpha$ to an integer $a$ and set
$\theta_0=(a^2+h)/M$ with $h\in\{0,\ldots,B^3\}$. For nonendpoint
digits the discarded neighbourhood handles the shift $h/M$ and
rounding error at most $B/(2M)$. For each endpoint and $l$ exclude
$h$ giving distance at most $3B/M$ before rounding back. At most
$2(2B+1)(6B+2)<B^3$ integers are excluded, since the progression
of candidate numerators has step one and length less than $M$.
Restoring the rounding error leaves distance at least
$3B/M-B/(2M)>2B/M$ for both endpoints. This includes $\alpha=0$.
\end{proof}

At each of the two exceptional indices $j$ in succession use
\begin{equation}\label{eq:radix}
 \copyeq{B_j=(j product_(1<=k<j)(m_k+3))^6, m_j=M^2 with M chosen by the arithmetic lemma}{
 B_j=\left(j\prod_{1\le k<j}(m_k+3)\right)^6,\qquad
 m_j=M^2,\quad M=M(B_j)}
\end{equation}
from the lemma, using its digit set. The symbol $M$ here denotes the
modulus, distinct from the digit count $M_j$. Before a pair make sure
the accumulated exceptional logarithms are at most its first index,
by extending the preceding ordinary run. Then the two successive
$\log m_j$ are $O(j\log^2 j)$ and $O(j\log^3 j)$, respectively, by
the bound on $\log M$. This verifies \eqref{eq:logsize} as well as
\eqref{eq:digits}.

\begin{lemma}\label{lem:old4}
For every $K$ and every $\alpha\in\R$, $C_K-\alpha F_*$ has empty
interior.
\end{lemma}
\begin{proof}
At an exceptional index $j>K$ put $\rho=w_{j-1}$. Each prefix
below $j$ of either set has value $l\rho+O(B_j w_j)$ for some
integer $|l|\le B_j$. Indeed successive substitution expresses each
earlier width as a nonnegative integral combination of
$\rho,w_j,w_{j+1},w_{j+2}$ with coefficient sum at most
$\prod_{k<j,\ k\ge1}(m_k+3)$. The original coefficients are bounded
by $3(k+2)^{3/2}m_k$ for $k\ge1$ and by a constant at zero.
In particular, writing $Q=\prod_{1\le k<j}(m_k+3)$, the sum of the
absolute coefficients after substitution is at most
$O(j^{5/2}Q^2)$, smaller than $(jQ)^6=B_j$ for large $j$.

Suppose $s=x-\alpha y$ with $x\in C_K$, $y\in F_*$, and the chosen
representation of $y$ has no mark starting at $j-1$. Its coefficient
at $j$ is at most $2(j+2)^{3/2}$ in absolute value. The tail after
$j$ in both sums is $O((j+3)^{3/2}w_j)$. For digit $d$ of $x$
we thus need
\begin{equation}\label{eq:necessary}
 \copyeq{distance mod 1 of s/rho+l alpha-d/m_j from 0 <= C(1+|alpha|) B_j/M^2}{
 \|s/\rho+l\alpha-d/m_j\|_{\T}\le C(1+|\alpha|)B_j/M^2,}
\end{equation}
using $m_j\le\rho/w_j\le m_j+1$. For fixed $\alpha$ this is less
than $B_j/(2M)$ eventually. Hence \eqref{eq:kakeya} excludes the
whole interval $\|s/\rho-\theta_0\|_{\T}<B_j/(2M)$ for such
representations. In any open interval take a late exceptional pair
$i,i+1$. Fit one such excluded interval for $j=i$ inside it.
Its length $\rho B_i/M$ exceeds twice the next period $w_i$,
so fit a second one inside it for $j=i+1$. A representation surviving
both tests would require consecutive starts in the same mark string.
This proves the lemma.
\end{proof}

\subsection{Simultaneous gaps along curves for lag six}
Here a much larger exceptional radix is permitted. The following
elementary deletion argument deals with all the functions that will
appear in the construction.

\begin{lemma}\label{lem:randomholes}
For fixed positive integers $i,R$, all sufficiently large $m$ admit
a set $D$ as in \eqref{eq:digits} at index $i$ with radix $m$,
such that for every list of at most $R$ affine functions
$a_l+b_l t$ with $1/R\le|b_l|\le R$, one integer
$N/3<t<2N/3$, $N=\lfloor m^{1/4}\rfloor$, satisfies
\begin{equation}\label{eq:randomdigits}
 \copyeq{dist(a_l+b_l t,D)>R for every l}{
 \dist(a_l+b_l t,D)>R\qquad\text{for all }l.}
\end{equation}
\end{lemma}
\begin{proof}
Omit functions with $|a_l|>2m$, which are harmless for large $m$.
Round intercepts to mesh $1/4$ and slopes to mesh $1/(4N)$.
Errors on $[0,N]$ are at most one and rounded slope moduli lie in
$[1/(2R),2R]$. There are polynomially many rounded lists for fixed
$R$. For each proposed $t$ mark all digit positions within $R+2$
of a rounded value. At most $O_R(1)$ proposals touch either required
endpoint. Each other proposal marks $O_R(1)$ digits and each digit
is marked by $O_R(1)$ proposals by the lower slope bound. Greedily
choose at least $c_R N$ proposals with disjoint marked sets.

Delete each interior digit independently with probability
$1/(100(i+1)^2)$. For each chosen proposal all its marks are deleted
with probability bounded below by a positive constant depending only
on $i,R$, independently across these proposals. The probability of
failure for a list is at most $\exp(-c_{i,R}N)$. Summing over the
rounded lists gives $o(1)$. By Markov's inequality the probability
of deleting more than $m/(2(i+1)^2)$ digits is at most $1/50$.
The nineteen missing digits and one possible parity adjustment fit
the remaining allowance. Removing an extra interior digit cannot
invalidate the gaps.
\end{proof}

At each exceptional $j$ use Lemma~\ref{lem:randomholes} with
$R=R_j=\lceil j^2\prod_{1\le h<j}(m_h+3)^4\rceil$, and choose $m_j$
large enough also for the universal lower bound on radices.

\begin{lemma}\label{lem:old6}
Let $F'\subseteq F$ be compact. Let $h(s,f)$ be $C^2$ on a
neighbourhood of the product of an open interval and $F'$, with
$|\partial_s h|$ bounded away from zero there. For every $K$ the
set of $s$ for which $h(s,f)\in C_K$ for some $f\in F'$ is relatively
closed with empty interior.
\end{lemma}
\begin{proof}
Closedness follows from compactness. Work inside any compact subinterval
with nonempty interior. On a slightly enlarged neighbourhood bound
the first and second derivatives and the reciprocal lower slope by $C$.
Take a late exceptional pair $i,i+1$. At $j=i$ consider representations
of $f$ having no mark at $j-1$. In each prefix below $j$ take one
representative $f_l$ among these points of $F'$. Any other such
point of the prefix differs by at most $6w_j$. For each representative
and each prefix value $b$ of $C_K$ below $j$, expand at an interior
point $s_0$ to obtain
\begin{equation}\label{eq:curved}
 \copyeq{(h(s_0+w_j t,f_l)-b)/w_j = (h(s_0,f_l)-b)/w_j + partial_s h(s_0,f_l)t + O_C(w_j N^2)}{
 \frac{h(s_0+w_jt,f_l)-b}{w_j}
 =\frac{h(s_0,f_l)-b}{w_j}+\partial_s h(s_0,f_l)t+O_C(w_j N^2).}
\end{equation}
Here $N=\lfloor m_j^{1/4}\rfloor$, so $w_jN^2\le w_{j-1}m_j^{-1/2}$.
The number of pairs of prefixes is at most
$2\prod_{1\le u<j}(m_u+3)^2\le R_j$. Apply
\eqref{eq:randomdigits} to the affine terms simultaneously. On the
interval of radius $w_j$ about $s_0+w_jt$, allowing for the choice of
representative, variation of $s$, Taylor error and the tail of $C_K$
costs at most $7C+2<R_j$ in digit units. Thus none of these
representations can work. Repeat with $j=i+1$ about the centre of
the retained interval. The new interval fits inside since
$w_{i+1}m_{i+1}^{1/4}=o(w_i)$. A point of the resulting interval could belong to a represented
set only if that representation had two consecutive marked indices,
which is forbidden.
\end{proof}

\section{From abstract paths to compact sets on the line}\label{sec:tags}

Fix one of the two lags, a type, and a sufficiently late $K$. Write
$\lambda=P$ or $\lambda=\lambda_z$, as appropriate. A tag now means
an actual shift on the line. Use the seven shifts
$\mathcal T=\{0,100,\ldots,600\}$, one for vertices, three for paths
and three for midpoints, the latter two groups indexed by edge colour.
All coordinates before adding the shifts lie in $[-10,10]$ for
sufficiently large $K$. Indeed each mark has absolute contribution
at most $w_j$ before scaling. For lag four use \eqref{eq:table} and
\eqref{eq:adjust}, summing at most $(j+2)^{3/2}w_j$ per start or
switch and using $P_0=1$. For lag six the principal positions have
size at most $\lambda_z(w_{K-1}+2w_{H_z})$. In the last expansions
the offsets are marks at scale one or $\theta$ plus at most
$(1+z\theta)w_{H_z}$, by following the repeated words one at a time.

\subsection{One layer}
Use the following sets at the indicated tags.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Put $\lambda C_K$ at the vertex tag only on the source side.
\item Represent each midpoint by the larger endpoint of its original
edge, scaled by $\lambda$, at the midpoint tag for that colour, on
the target side only. At the tag for higher-place edges also add the
local coordinate zero to both sides. No larger endpoint equals zero.
\item In each colour place the expanded paths, endpoints included,
at the path tag on \emph{both} sides. Remove loops in a fixed order
within each walk before using it, deleting the subwalk between two
visits to the same position. This preserves the endpoints and the
allowed steps. Include the closure on both sides.
\end{enumerate}
For large $K$, different edges in one colour have disjoint walks by
the zero-displacement conclusions of Propositions~\ref{prop:fourlocal}
and \ref{prop:sixlocal}, since that colour is a matching. Thus path
membership is unique. For a fixed edge place the possibilities are
finitely many compact cylinder sets and their translates. The loop
deletions depend only on the finite prefix, since changing the tail
only translates the walk. For $h\to\infty$ the original endpoints
tend to zero by the vanishing of the digits below $h-1$. The extra
limit points in (iii) are null, as made precise below.

Direct the abstract path as in Lemma~\ref{lem:digits}. For an edge
with scaled endpoints $u<v$ write its simple walk as
$u=z_0,z_1,\ldots,z_m=v$. Denote the vertex, path and midpoint tags
by $T_V,T_P,T_M$ for this colour. If $u$ points to $v$, use each
successive arrow of
\[
 \copyeq{u+T_V -> z_0+T_P -> ... -> z_m+T_P -> v+T_M}{
 u+T_V\ \longrightarrow\ z_0+T_P\ \longrightarrow\ \cdots\
 \longrightarrow\ z_m+T_P\ \longrightarrow\ v+T_M.}
\]
If $v$ points to $u$, use only $v+T_V\to z_m+T_P\to v+T_M$.
Keep all unused common points fixed. Each vertex begins exactly
one route and each midpoint ends exactly one. The internal positions
are distinct across routes, with each used once as a source and
once as a target. The result is an all-point bijection using only
tag differences, the final signed steps, and zero. All belong to
$\Gamma_0$ for lag four and $\Gamma_0+\theta\Gamma_0$ for lag six.
The two lengths are equal and positive by the incidence count in
Section~\ref{sec:digits}.

\subsection{A compact set controlling the limits}
For lag four use $L_{\rm type}=L=\mathcal T+F_*$ and write $Y=F_*$.
All positions are at distance at most $P w_{K-1}$ from $L$, and
the new closure points lie in $L$. For lag six write $Y=F$ and let
$F_{\ge H}$ allow only starts at least $H$. Use
\begin{equation}\label{eq:compactlimit}
 \copyeq{L_z=tags+B_z+lambda_z F_(>=H_z), L=union_(z>=1) L_z union (tags+(F union theta F))}{
 L_z=\mathcal T+B_z+\lambda_z F_{\ge H_z},\qquad
 L=\bigcup_{z\ge1}L_z\ \cup\ \big(\mathcal T+(F\cup\theta F)\big).}
\end{equation}
Then the distance bound is $\lambda_z w_{K-1}$ to $L_z$, and the new
closure points lie in $L_z$. For compactness of $L$, note that an
offset in the unscaled word from zero to $-w_i$ is a member of
$F+\{0,-w_i\}$ by the mark representation. An offset in the repeated
part is within $(1+z\theta)w_i$ of $\theta F$. These estimates hold
for the actual offset lists $B_z$, taken without adding extraneous
elements. Also $\lambda_z F_{\ge H_z}$ tends uniformly to zero.
Thus all limits as $z\to\infty$ are accounted for in \eqref{eq:compactlimit}.

For both constructions $L$ is covered by countably many compact affine
copies of $Y$, hence is null by \eqref{eq:cover6} or \eqref{eq:cover4}.
Each \emph{finite} union of type sets is covered by finitely many such
copies. Each layer is covered by countably many compact translates
of $\lambda C_K$ and affine copies of $Y$, using the cylinders in
(i)--(iii). It follows also that each layer is nowhere dense, by
Lemmas~\ref{lem:old4} and \ref{lem:old6} with constant second parameter
and by Baire's theorem.

\subsection{What must be isolated}
Given a finite list of translations, subtract all possible tag
differences from the list. Choose the type using
Proposition~\ref{prop:fourlocal} or \ref{prop:sixlocal}, and then take
$K$ sufficiently large. A measurable matching modulo null sets within
this layer using the given list is impossible.

Indeed project a vertex to itself and a midpoint to its abstract
midpoint. Project each common path position to the larger original
endpoint. For a fixed edge place, prefix and position along the
walk, changing the local coordinate to that of the larger endpoint
is a fixed translation. The path positions therefore give the
countably many common copies allowed in Lemma~\ref{lem:digits}.
One unit of probability has length $\lambda|C_K|$,
and the total copy measure is finite by disjointness and boundedness.
The correspondence with the labelled copies is measurable in both
directions. For each colour the prefix and position sets are disjoint
after loop deletion, and there are only countably many. The midpoint
measure was defined by exactly this translation from the larger endpoint.
Discard the extra closure points, the special point at zero in (ii)
and their matched partners, all null. A proposed translation between
tags $T$ and $T'$ compares untagged coordinates at displacement
$t+T-T'$ if the actual shift is $t$. Its projections therefore lie
on the same or incident original edges. Each is at most two steps
from a common vertex in the subdivision, so the projected distance
is at most four.
Lemma~\ref{lem:digits} gives a contradiction. The argument remains
valid if equal additional copies of either side, or both, are put
on the two sides as common summands. Such copies at midpoints cancel
in \eqref{eq:integerpath} just as those at vertices do.

\section{Isolation against maps chosen after the sets}\label{sec:isolate}

Fix an ambient dimension $p\ge1$ and first coordinate vector $e$.
A layer in $\R^p$ is a layer from Section~\ref{sec:tags} times a
thin closed transverse cube centred at zero, translated by the
same vector $u$ on both sides. Omit the cube when $p=1$. Put
$D=Le$ and $D_\nu=L_\nu e$ for each enumerated type $\nu$. Use the
following families of allowed replacement maps.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For lag four take all invertible affine maps.
\item For lag six take all translations and all smooth diffeomorphisms
$f$ for which, at every point, some derivative of $f-\Id$ of positive
order is nonzero.
\end{enumerate}
Both families are closed under inversion. Indeed
$f^{-1}-\Id=-(f-\Id)\circ f^{-1}$, so a constant Taylor series for
one displacement gives one for the other at the corresponding point.
The second family contains every real analytic diffeomorphism of
$\R^p$, by connectedness and analytic continuation.

\subsection{Avoiding earlier layers and nontranslations}
Suppose finitely many earlier layers have been placed. Denote the
union of their first-coordinate projections on both sides by $P$.
For fixed $f$ as above, the following conditions on $u$ each hold
on a closed set with empty interior, the second only being imposed
for a nontranslation.
\begin{equation}\label{eq:old}
 \copyeq{first coordinate of f(u+D) meets P union L, or f(u+D) meets u+D for a nontranslation}{
 \operatorname{pr}_1 f(u+D)\cap(P\cup L)\ne\varnothing,\qquad
 f(u+D)\cap(u+D)\ne\varnothing.}
\end{equation}
Closedness follows from compactness. We prove the interior assertion
locally, so regularity and invertibility of the derivative on a
neighbourhood suffice with the indicated nonvanishing derivatives.

In the affine case $f(x)=Ax+b$, the first condition places the
nonconstant affine functional $(Au+b)_1$ in a countable union of
translates of $\lambda C_K-\alpha F_*$ and of two-term linear
combinations of $F_*$, where $\alpha=(Ae)_1$. These are compact
nowhere dense sets by Lemma~\ref{lem:old4} and \eqref{eq:cover4}.
Use openness of the functional and Baire's theorem. For the second
condition choose a nonconstant component of $(A-\Id)u+b$ and use
the same two-term estimate.

In the second family, cover $D$ by the countably many compact pieces
$(a+bF')e$ from \eqref{eq:compactlimit}, with $F'\subseteq F$ compact.
For an earlier target projection $c+d C_K$, $d\ne0$, fix a centre
$u_0$. The gradient of $f_1$ is nonzero on the translated input.
Cover $F'$ by finitely many compact pieces, on each of which one
coordinate derivative of $f_1$ has modulus bounded below, also for
centres near $u_0$. In that coordinate direction $v$ use
Lemma~\ref{lem:old6} for
\[
 \copyeq{h(s,x)=(f_1(u+s v+(a+b x)e)-c)/d}{
 h(s,x)=\frac{f_1(u+sv+(a+bx)e)-c}{d}.}
\]
The contact set for each piece is relatively closed and cannot contain
a ball, by restriction to lines in that direction. This proves the
required local assertion.

For a target $c+d F$ solve the scalar equation
$f_1(u+(a+bx)e)=c+dy$ for one coordinate of $u$ locally. The possible
centres are covered by countably many Lipschitz images of bounded
patches in $\R^{p-1}\times F^2$. Their $p$-volume vanishes, since
\eqref{eq:cover6} covers such an image by
$O(\delta^{-(p-1)-0.42})$ balls of radius $O(\delta)$ along the same
subsequence. The original contact sets for compact pieces are closed,
so Baire's theorem again applies.

For self-contact write $z=u+ae$, $a,b\in L$, $G=f-\Id$.
We need $G(z)=(b-a)e$. At $DG(z)\ne0$ solve one component equation
as before and subtract $ae$. At a point of first nonzero derivative
of order $k\ge2$ a derivative of order $k-1$ of a component vanishes
and has nonzero gradient. For each such choice these points are
covered by countably many $C^1$ hypersurface patches. Subtracting
$ae$ costs only one factor $F$ in the covering estimate. Both
possibilities have volume zero. This proves \eqref{eq:old}. In
particular the separation from earlier layers uses their first
coordinates alone.

\subsection{Uniform control in one stage}
Use a fixed large closed cube $Q$ containing all anticipated layers
and $u+D$, $|u|\le1$, in its interior. At stage $n$ work with a
compact family $\HH_n$ of maps on $Q$, increasing with $n$.
For lag four use affine maps with
$\|A\|,\|A^{-1}\|,|b|\le n$, and $A=\Id$ or $\|A-\Id\|\ge1/n$.
For lag six use the union over integers $1\le k,H\le n$ of the
following families. With $r=\max(2p+2,k+1)$ bound all derivatives
through order $r-1$, including the value, and the Lipschitz constants
of the derivatives at order $r-1$, by $H$. Impose the lower Lipschitz
bound $1/k$ and require either a translation or, at every point, a
partial derivative of $f-\Id$ of order $1$ to $k$ with modulus at
least $1/k$ in some component. Include the identity separately.
Compactness follows from Arzel\`a--Ascoli on the derivatives and the
closed conditions. In each family translations and nontranslations
form disjoint compact parts. The proof of \eqref{eq:old} needs only
the indicated finite regularity. Every allowed map and its inverse
eventually belong on $Q$, since compactness first gives a finite
order and lower bound, after which only finitely many derivative
bounds are needed. A lower Lipschitz bound follows by bounding the
inverse derivative on the convex hull of the image.

Write $\mathcal N_n(\delta)$ for the size of a uniform $\delta$-net
in this family. For lag four polynomial size in $1/\delta$ suffices.
For lag six we may take
\begin{equation}\label{eq:net}
 \copyeq{log N_n(delta) <= C_n delta^(-p/(2p+2)) log(1/delta)}{
 \log\mathcal N_n(\delta)\le C_n\delta^{-p/(2p+2)}\log(1/\delta).}
\end{equation}
On boxes of side $c_n\delta^{1/(2p+2)}$ use Taylor polynomials through
degree $2p+1$, rounding their coefficients in local coordinates
to mesh $c'_n\delta$. The remainder is uniformly bounded by a small
multiple of $\delta$. There are polynomially many codes per box.
Choose a map of the family for each nonempty full code, taking the
constants small enough that the diameter per code is at most $\delta$.

\begin{lemma}\label{lem:centres}
At a fixed stage set $J_n=\bigcup_{\nu\le n}D_\nu$. Given $h$ open
balls of possible centres within $|u|<1$, possibly overlapping, one
can place $M$ distinct centres in each, for some arbitrarily small
$\delta>0$, so that for \emph{every} $f\in\HH_n$, in each ball fewer
than $M/(2(n+1))$ of its assigned centres $u$ have
\begin{equation}\label{eq:collision}
 \copyeq{dist(f(u+J_n),v+J_n)<=delta for some other centre v}{
 \dist\big(f(u+J_n),v+J_n\big)\le\delta}
\end{equation}
for some other centre $v$ anywhere in the stage.
\end{lemma}
\begin{proof}
Use $\delta=w_j$ along the relevant subsequence. Take
$(\gamma,\beta)=(0.35,0.15)$ or $(0.21,0.55)$ for lag four or six,
respectively. The \emph{finite} union $J_n$ has a net of size
$O_n(\delta^{-\gamma})$. Choose $M=\lceil\delta^{-\beta}\rceil$
independent uniform points per ball, independently across balls.
For $f$ fixed, conditional on $v$, contact within $2\delta$ has
probability at most $C\delta^{p-2\gamma}$. Indeed each pair of net
points gives a set of possible $u$ of diameter $O_n(\delta)$ by
the two Lipschitz bounds. Constants may depend on the balls.

If the count fails for a net representative at radius $2\delta$,
choose one witness per offending source. Colour the $hM$ indices
independently left or right with equal probabilities. Since a
witness is distinct from its source, some bipartition puts at
least one quarter of these directed pairs from left to right. Fix the bipartition and the designated left
sources, then condition on the right points. For each designated
source the contact probability with any right point is at most
$C' M\delta^{p-2\gamma}$ and the tests are conditionally independent.
There are at most $3^{hM}$ choices of the partition and designated
sources. A union bound gives failure probability at most
\[
 \copyeq{h N_n(delta) 3^(hM) (C'' delta^(p-2 gamma-beta))^(M/(8(n+1))) tends to zero}{
 h\mathcal N_n(\delta)3^{hM}
 \left(C''\delta^{p-2\gamma-\beta}\right)^{M/(8(n+1))}
 \longrightarrow0.}
\]
Indeed $p-2\gamma-\beta\ge0.15$ or $0.03$, respectively, and in
the second case $p/(2p+2)<0.55$. Approximation from the net restores
radius $\delta$. This is uniform over the family.
\end{proof}

\subsection{The quantifiers in the construction}
Enumerate all types once. At stage $n$ choose $\epsilon_n$ positive
below $1/n$ and all earlier margins $\eta_i$. For each tuple of $n$ maps in $\HH_n$,
adding the identity to the tests, choose a centre of norm less
than $\epsilon_n/3$ avoiding both conditions
\eqref{eq:old} as applicable. Compactness of the sets gives positive
separation. At least half of each margin is retained on an open
ball of centres and a neighbourhood of the tuple, with the two
compact parts of each map family kept separate. Keep the ball inside $|u|<\epsilon_n/3$. Take a finite subcover of
tuple space. For each neighbourhood and each of the first $n$ types assign one copy of
its ball. Apply Lemma~\ref{lem:centres}. Remove exactly those centres
offending for the identity. For every actual tuple, in each assigned
ball at least half the centres remain free of contact with any other
centre for the entire tuple including the identity.

Take $\eta_n>0$ smaller than the least of the finitely many separation
margins, $\delta$ and $\epsilon_n$, divided by $10(1+L_n)$ where
$L_n\ge1$ bounds the Lipschitz constants. At every retained centre
place its assigned type of layer with $K>n$ large enough for disjointness within
colours and for $\lambda w_{K-1}<\eta_n/3$. Take a transverse cube
of positive side and radius below $\eta_n/3$. The layer is then
within $\eta_n$ of $u+D_\nu$ and within $\epsilon_n$ of $D$.
Every future layer is within $\eta_n$ of $D$. The identity tests
give disjointness. Add $D$ itself to both final sets. They are
compact by convergence to $D$, have equal positive volume and are
nowhere dense by the countable coverings and Baire's theorem. The
all-point bijection uses the same finite set of axial translations
in every layer, including all transverse slices, and fixes $D$.

Now take \emph{any} finite list of permitted maps together with their
inverses. For its axial translations, with all tag differences removed
in turn, choose the type of Section~\ref{sec:tags}. At sufficiently
late stages it is represented, $K>n$ exceeds the required threshold,
the maps are in $\HH_n$, and no nonzero transverse translation in
the list fits inside a layer. Pad by identities and use the ball for
the tuple and type. At a surviving contact-free centre no map can
lead to an earlier layer, to $D$, to a future layer, or to another
layer of this stage. No nontranslation can act within this layer.
Indeed all the approximations cost at most $(1+L_n)\eta_n$. The same
tests on inverses exclude incoming contacts.

Thus for every fixed competitor, at \emph{each} sufficiently late
stage some entire layer of the chosen type admits only axial contacts,
in either direction. Neither its type nor its centre has to be
selected measurably as a function of the competitor. All the layers
were placed before the competitor was specified.

Only axial translations remain in the layer. A measurable bijection
modulo null sets restricts by Fubini to such a bijection on almost
every transverse slice of this positive-volume layer. The allowed
maps and inverses preserve null sets. This contradicts
Section~\ref{sec:tags}. The argument also excludes matches after
adding finitely many common copies of either input. Translating
the copies apart and undoing their shifts on both sides only composes
the finite list with translations. Both permitted families are closed
under these pre- and post-compositions. We use this fact next.

\section{Reducing the list and prescribing its span}\label{sec:compression}

We first turn many moves in a finitely generated group on one axis
into a short list. This is an operation on pairs of sets. It is
important that the extra copies it uses occur with the same multiplicity
on both sides.

\begin{lemma}\label{lem:compress}
Let $A,B$ be bounded subsets of $\R^p$ equidecomposable by finitely
many axial translations in $\sum_{j=0}^{r-1}\Z g_j$, $g_0>0$, $r\ge3$,
identifying axial vectors with scalars. There are $a,b\ge0$ and
disjointly placed translates on each side representing
\begin{equation}\label{eq:copies}
 \copyeq{left (a+1)A+bB, right aA+(b+1)B}{
 (a+1)A+bB\quad\text{and}\quad aA+(b+1)B}
\end{equation}
that are equidecomposable by zero and $r$ positive translations
generating the same group. All placement shifts are in the group.
Compactness is preserved.
\end{lemma}

\begin{proof}
For each used $t$ fix $t=\sum c_j g_j$. Choose an integer $C\ge10$
larger than $\sum|g_j|$, every $\sum|c_j|$, $\sum|c_j g_j|$,
and $1+\diam(A\cup B)+\max |t|$. Take a multiple $q$ of four
larger than $10^4 C$, and choose a large integer $N$ so that
\begin{equation}\label{eq:generators}
 \copyeq{T=Ng_0+g_(r-1)>10^4 C q^(r+1), v_0=T, v_i=q v_(i-1)+g_(i-1), V=v_(r-1)}{
 \begin{aligned}
 T&=N g_0+g_{r-1}>10^4 Cq^{r+1},\qquad v_0=T,\\
 v_i&=qv_{i-1}+g_{i-1}\quad(1\le i<r),\qquad V=v_{r-1}.
 \end{aligned}}
\end{equation}
These generate the old group, by first recovering $g_0,\ldots,g_{r-2}$
and then $g_{r-1}$. Put $L=q/4$, $P=3q/4$. Call the positions $hV$
and $hV+PT$, $h\in\Z$, the two columns.

\smallskip\noindent
\emph{A word avoiding both columns.}
For each $t$ we construct a word of signed steps from $v_0,\ldots,v_{r-2}$
whose sum is $PT+t-d_tV$ with $d_t\in\Z$, starting and ending with
$+T$. Every nonempty proper partial sum has distance greater than
$T/2$ from both columns. Begin with $L$ steps $+T$ then $L$ steps
$+v_1$, reaching $a_0=L T+L v_1$. Implement
\[
 \copyeq{t=c_(r-1) T+(c_0-Nc_(r-1))g_0+sum_(j=1)^(r-2)c_j g_j}{
 t=c_{r-1}T+(c_0-Nc_{r-1})g_0+\sum_{j=1}^{r-2}c_j g_j.}
\]
Use the $T$ term directly. For each $+g_j$ take $+v_{j+1}$ followed
by $q$ copies of $-v_j$, negating the steps for $-g_j$. Omit every
$\pm V$, so $d_t=c_{r-2}$. Return by $L$ steps $-v_1$ and finish
with $P-L$ steps $+T$.

For the distance check reinsert omitted multiples of $V$.
At completed generator blocks during the implementation of $t$
the deviation from $a_0$ is at most $4CT$, using
$Ng_0=T-g_{r-1}$ even during the long run of $g_0$ blocks. Also
\begin{equation}\label{eq:super}
 \copyeq{|v_i-q^i T|<=2C q^(i-1) < T/(100q), 1<=i<r}{
 |v_i-q^iT|\le2Cq^{i-1}<T/(100q)\qquad(1\le i<r).}
\end{equation}
Within a $g_0$ block the extra deviation is at most $2qT$, small
compared to $a_0$ and $V-a_0$, both of order at least $q^2 T/5$.
For $j\ge1$ the partial block displacements after replacing $v_i$
by $q^iT$ are multiples of $qT$. The approximate $a_0$ has residue
$qT/4$ modulo $qT$, whereas the columns have residues $0,3qT/4$.
It suffices to compare with $|h|\le4$ after reinsertion, since one
partial block moves by at most $2V$. Replacing the terms in $a_0$,
the partial block and $hV$ costs less than $T/10$ by
\eqref{eq:super}, leaving more than $T/2$ even after the $4CT$
deviation. On the initial and final $T$ runs the distance at proper
sums is at least $T-|t|$. With at least one $v_1$ still present on
either outer $v_1$ run the position lies between $LT+v_1-|t|$
and $a_0+|t|$, also away from both columns.

\smallskip\noindent
\emph{A bipartite path for a move.}
Write the word as $u_1,\ldots,u_l$. From a left position $hV$
go by $+T$ to the right and return by a zero edge to the left.
For each subsequent $u_i$ first go by $+V$ to the right. For
$u_i=-v_j$ traverse the $v_j$ edge backwards to the left. For
$u_i=+v_j$ return by a zero edge to the left, traverse $+v_j$
to the right, and unless finished return by a zero edge to the left.
The terminal point is on the right at
\[
 \copyeq{h'V+PT+t, h'=h+l-1-d_t}{
 h' V+PT+t,\qquad h'=h+l-1-d_t.}
\]
Interior positions carry copies of $A$. Place the terminal copy of
$B$ at $h'V+PT$, subtracting $t$, so $y=x+t$ there gives exactly
the intended last edge for $x\in A$ using this move.

All interior positions avoid both columns by more than $T/2$,
using the preceding partial sums also immediately after $+V$.
Successive positions on either one side increase by at least
$\min(T,V-v_{r-2})$ before terminal adjustment. In particular a
backward step costs only $v_j$ of the vertical increase $V$.
Thus the adjustment by $|t|<C$ still leaves separations exceeding
$\diam(A\cup B)$. For different words choose the starting heights
successively so their full ranges are more than $2V$ apart.

\smallskip\noindent
\emph{Selecting a path pointwise.}
On the first column take all heights between the least and greatest
start heights inclusive, putting $A$ on the left at all of them and
on the right except at the lowest. On the second take all heights
between the least and greatest terminal heights, putting $B$ on the
right at all of them and on the left except at the highest. The
columns are separated even after all intermediate heights are filled.
Every path has equally many internal positions of either side.
If their total on the left is $I$, the common multiplicities are
$a=I+\max h-\min h$ and $b=\max h'-\min h'$, where the extrema are
over the finitely many words. This gives \eqref{eq:copies}.

For each $x$ reserve its chosen left start in the first column. Match
the lower left copies by $+V$ and the higher by zero. For its image
$y$ reserve the corresponding right endpoint in the second column.
Match left copies below that height by zero and those at or above
it by $+V$. Along the path chosen by $x$ take the odd-numbered
edges, starting with edge one. On all its other paths take the
even-numbered edges, matching just their interiors. Unchosen paths
require no assumption that $x+t$ belongs to $B$. The initial
bijection makes the two reservations consistent. In particular every
right terminal point reserved for $y$ is reached by the active path
for its unique preimage. Every matched edge
is used from left to right, hence only $0,v_0,\ldots,v_{r-1}$ occur.
\end{proof}

\subsection{An arbitrary prescribed direction space}
For $1\le d\le p$ fix a $d$-dimensional linear subspace $E\subseteq\R^p$.
Choose axes so it is spanned by the first $d$ coordinate vectors.
Use the compact pair from Section~\ref{sec:isolate} with lag four or
six. Apply Lemma~\ref{lem:compress} to its axial moves with $r=4$
or $12$, respectively, since $w_0=1$ also generates all the tag
shifts. Write $A_0,B_0$ for the resulting pair. Its obstruction is
unchanged by the common-copy assertion at the end of
Section~\ref{sec:isolate}.

Put $v_0'=0$, choose one of the positive axial moves $v_1'$,
and let $v_i'$ be the $i$th coordinate vector for $2\le i\le d$.
Write $\Delta=\co\{v_0',\ldots,v_d'\}$ and let $c$ be its barycentre.
For $D_1$ take the positive-length compact first-coordinate projection
of the vertex tag in one fixed earlier layer, and set
$D'=D_1\times[-2,2]^{p-1}$. For large $R$ form
\begin{equation}\label{eq:simplex}
 \copyeq{A=A_0 union all (D'+R(v'_i-c)), B=B_0 union all (D'+R(v'_i-c)+v'_i), 0<=i<=d}{
 \begin{aligned}
 A&=A_0\cup\bigcup_{i=0}^d\big(D'+R(v_i'-c)\big),\\
 B&=B_0\cup\bigcup_{i=0}^d\big(D'+R(v_i'-c)+v_i'\big).
 \end{aligned}}
\end{equation}
Each union is disjoint, since the vertices are distinct and different
from $c$. This costs $d-1$ new moves. To check the obstruction, undo
all possible input and output shifts in the finite list of competitors,
including shifts of these new components, and include inverses.
For sufficiently late selected layers \eqref{eq:old} separates the
first coordinate from $D_1$ as well, since the layer supplying $D_1$
is then an earlier one. Extra transverse width cannot affect this
test. The contradiction of Section~\ref{sec:isolate} still applies.

The convex hull of the added source components is
$\co D'+R(\Delta-c)$, containing $A_0$ for large $R$ since $\Delta-c$
contains a relative ball about zero in $E$ and the transverse coordinates
of $A_0$ stay in $[-1,1]$. Likewise the added targets enclose $B_0$.
With Minkowski addition we get
\begin{equation}\label{eq:hull}
 \copyeq{conv B=conv D'+(R+1)(Delta-c)+c=conv A+Delta, width_l(B)-width_l(A)=width_l(Delta)}{
 \co B=\co D'+(R+1)(\Delta-c)+c=\co A+\Delta,\qquad
 w_\ell(B)-w_\ell(A)=w_\ell(\Delta),}
\end{equation}
where $w_\ell$ is the range width of a linear functional $\ell$.
If a list $S$ of translations realizes any all-point equidecomposition
and $\ell(S-S)=\{0\}$, the projected sets differ by a translation
and their widths agree. Thus $w_\ell(\Delta)=0$, so $\ell$ is constant on the vertices
of $\Delta$, one of which is zero. Hence $\ell$ annihilates $E$.
Taking annihilators proves
$\operatorname{span}_{\R}(S-S)\supseteq E$.

For lag four Theorem~\ref{thm:two} now forces
\begin{equation}\label{eq:sharpnumber}
 \copyeq{|S|>=1+rank_Z <S-S> >= dim_R span_R(S-S)+4 >= d+4}{
 |S|\ge1+\rank_{\Z}\langle S-S\rangle_{\Z}
       \ge\dim_{\R}\operatorname{span}_{\R}(S-S)+4\ge d+4.}
\end{equation}
Our list has $5+d-1=d+4$ members and attains all inequalities.
Taking $d=p=1$ and invoking Theorem~\ref{thm:fourline} proves
minimality even among initial isometries of both signs on the line.
For lag six the same construction gives $d+12$ translations against
the larger family, in particular thirteen along one axis before
the simplex is needed. We do not claim sharpness of that upper bound.

\section{An odd-degree criterion for bounded-distance matching}\label{sec:odd}

Why did the common copies in Section~\ref{sec:compression} leave
the obstruction intact? For translations the answer extends to
common copies supported on translates of the two given sets.
The key distinction is between a common summand on the existing
sets and multiplication of both sets by two. We first prove the
matching result needed to make this distinction exact.

Use the conventions of Section~\ref{sec:transfer}, in particular the
measurable bipartition and the restriction to invariant conull sets.
Recall that $G^{[j]}$ allows opposite sides to be paired at distance
at most $j$. Bowen, Kun and Sabok \cite[Theorem~1.3]{BKS} obtain
a matching on the original edges for regular hyperfinite bipartite
graphings of odd degree. We allow the odd degrees to vary and to
occur in a subgraph. The cost is to allow distance three.

\begin{theorem}\label{thm:odd}
Let $G$ be a bounded-degree hyperfinite bipartite graphing with a
measurable perfect fractional matching. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Some measurable edge set $O$ has odd degree at every vertex.
\item There are bounded measurable integer weights on the edges,
possibly negative, with incident sum one at every vertex.
\item There is a measurable perfect matching in $G^{[3]}$.
\item There is a measurable perfect matching in $G^{[j]}$ for some
finite $j$.
\end{enumerate}
Three cannot be reduced even for graphs of maximum degree three.
\end{theorem}

\begin{proof}
Clearly (iii) implies (iv). For (iv) choose a shortest path for each
match measurably, breaking ties by the vertex labels. Add weights
$1,-1,1,\ldots,1$ along it. Only uniformly boundedly many paths
use any edge. This proves (ii), and taking odd weights gives (i).

Assume (i). Finite and one-ended components were treated in
Section~\ref{sec:transfer}. On the two-ended components take an extreme
fractional matching $\phi$. Keep its unit edges and match the double
rays of weight $1/2$ whose tails go to the same end as in that
section. The remaining double rays cross between the ends. Their number
$k$ in a component is finite, since each visits every separating ball.
If $k=0$ we are done on that component.

\smallskip\noindent
\emph{An odd number of crossing paths.}
Orient edges from left to right and use the antisymmetric flow
\begin{equation}\label{eq:omega}
 \copyeq{omega=2 indicator_O - 2 phi mod 4, divergence=+/-(2 degree_O-2)=0 mod 4}{
 \omega=2\mathbf1_O-2\phi\pmod4,\qquad
 \operatorname{div}\omega=\pm(2\deg_O-2)=0\pmod4.}
\end{equation}
For an end take the total inward flow through the finite boundary of
its infinite side of a separating ball. Two such sides for the same
end differ by finitely many vertices, so this flux is independent of
the ball. The two fluxes are opposite since the region left over is
finite. Modulo two, only edges of weight $1/2$ count. The two tails
of a double ray are eventually on different sides exactly for the
$k$ crossing paths, so the flux is $k$ modulo two. Indeed only finitely many paths
meet the boundary, and each contributes the change of the side
indicator between its two tails modulo two. If $k$ is odd,
direct all crossing paths toward the end with flux one modulo four.
Match left vertices to the right vertices ahead.

\smallskip\noindent
\emph{An even positive number of crossing paths.}
We first make a measurable sequence of choices of local directions,
then join consecutive choices. Use the separating balls of radius
$R$ from Section~\ref{sec:transfer}. Enlarge them temporarily to
radius $R+3$. They are still disjoint connected separators. On
each crossing path mark the interval from its first to its last
visit to each enlarged ball, using either direction on the path.
Thin the balls so that these intervals are disjoint for distinct
retained balls on each path. Indeed intervals are finite and a
fixed one meets only finitely many others. In the order toward one
end both first and last visits are strictly ordered, since reaching
a farther ball requires passing a nearer one. There are only $k$
paths to test. Use a maximal independent set in this locally finite
conflict graph, by the colouring argument of
Section~\ref{sec:transfer}. The retained sequence is again infinite
in both directions almost surely by the same mass transport.
Select reference balls by a second maximal independent set, forbidding
separations of at most $k$ places in this sequence. There are at least
$k$ spare balls between consecutive reference balls.

At a reference ball choose for half the paths one end toward which
to match left vertices, and for the rest the other end. The ends
can be distinguished there by the least labels of exterior neighbours
on the two infinite sides. Order the paths by the least labels of
their visits to the ball. These choices are only local. Between
successive reference balls order the pair by their centre labels,
and write $+$ for matching toward the second ball and $-$ for
matching toward the first. At each reference exactly $k/2$ paths have sign $+$ in this
convention. Thus as many paths switch from $+$ to $-$ as from $-$
to $+$. Pair these changes in label order and assign one different
spare ball between the references to each pair. At most $k/2$ balls
are needed.

On a $+$ to $-$ path leave a left vertex unmatched near this ball.
Use $+$ before it and $-$ after it. In consecutive path coordinates
with even vertices on the left, the pattern is
\[
 \copyeq{...,(-4,-3),(-2,-1),0 unpaired,(1,2),(3,4),...}{
 \ldots,(-4,-3),(-2,-1),\quad 0,\quad(1,2),(3,4),\ldots .}
\]
On the opposite switch the same pattern with the colours
interchanged leaves a right vertex unmatched. Each can
be chosen within $R+1$ of the centre by taking a visit to the original
ball and possibly one neighbouring vertex on the path. The ordered
visit intervals guarantee that all switches occur in the required
order. Reversing a local direction reverses both the order and the
signs, leaving the unmatched colour unchanged. At each reference
the actual matched direction agrees from either side.

It remains to join the two unmatched points $x,y$, left and right,
assigned to one ball. Join them through the centre inside radius
$R+1$. Contract every matched pair touched by this walk to a node,
including its partner even if off the walk. No other unmatched point
is present. In the contracted graph take a simple path
$x,P_1,\ldots,P_h,y$. Match $x$ to the right member of $P_1$,
the left member of $P_i$ to the right member of $P_{i+1}$, and
the last left member to $y$. For $h=0$ use the edge $xy$.
Every join uses at most three steps in $G$, one between the nodes
and at most one within each. All affected vertices lie in radius
$R+2$, so different repairs are disjoint. The choices use countable
path tests and orders on finite sets at individual balls or pairs
of consecutive references. In particular no global order of the
two ends was chosen. This proves (iii).

\smallskip\noindent
\emph{Sharpness.}
Take the binary path in Section~\ref{sec:digits} off its null ray.
Use two copies of its subdivision with old vertices on the left
and midpoints on the right. At each old vertex $x$ add a right
vertex $b_x$ adjacent to both copies of $x$ and a new left leaf
$a_x$ adjacent to $b_x$. Use the normalized sum of the copy
measures. This is hyperfinite, by pulling back the increasing
finite-prefix equivalences using one endpoint of each midpoint.
A perfect matching exists by matching each leaf first and using the
path orientations. A measurable one is impossible because the leaves
force the same reduction to Lemma~\ref{lem:digits}. For odd degrees
select the leaf edges and at each midpoint the edge to the lesser
endpoint in a fixed order, identically in the two copies. When the
selected degree at $x$ is even add both edges from its copies to
$b_x$. All degrees are now odd. Distance two between opposite sides
allows only distance one, proving optimality.
\end{proof}

\section{Common copies and the parity of multiplicities}\label{sec:law}

Let $\Lambda$ be any subgroup of translations of $\R^p$. Write
$\sim_{\rm a}$ and $\sim_{\rm m}$ for all-point equidecomposition
by finitely many translations from $\Lambda$ with arbitrary and
measurable pieces, respectively. Sums count disjoint tagged copies,
with free changes of tag. We treat equality of multiplicities here.
For results on bounded-distance injections under expansion and on
almost unperforation see Bernshteyn, Bowen and Weilacher
\cite[Theorems~1.15 and 1.35]{BBW}.

\begin{theorem}\label{thm:copies}
Let $A,B$ be bounded measurable sets. Let $C$ be a finite sum of
measurable subsets of copies of $A$ or $B$, possibly translated by
members of $\Lambda$. For every integer $k\ge1$,
\begin{equation}\label{eq:parity}
 \copyeq{kA+C measurably equidecomposable with kB+C iff A and B are measurably equidecomposable for k odd, arbitrarily equidecomposable for k even}{
 kA+C\sim_{\rm m}kB+C
 \quad\Longleftrightarrow\quad
 \begin{cases}
 A\sim_{\rm m}B & k\text{ odd},\\
 A\sim_{\rm a}B & k\text{ even}.
 \end{cases}}
\end{equation}
The translation list may change within $\Lambda$.
\end{theorem}

\subsection{A distance bound from a flow}
Here is the finite-neighbourhood estimate we need. The argument is
related to Whyte's use of Hall's condition in uniformly finite homology
\cite[Theorem~A]{Whyte}. Consider a bounded-degree graph with vertices
of two types, left and right. Edges may join vertices of the same type.
Assume a real antisymmetric flow with divergence $1$ on the left,
$-1$ on the right and sum of incident absolute values bounded by an
integer $M$. Suppose every vertex is within $d\ge1$ steps of one
of the other type, and $d$-balls have at most $J$ vertices.

\begin{lemma}\label{lem:Hall}
A perfect matching between types exists, without a measurability
requirement, at distance at most
\begin{equation}\label{eq:Rhall}
 \copyeq{R=3d+M(5+ceil(log_2(2J))+ceil(log_2(2J(J+1))))}{
 R=3d+M\big(5+\lceil\log_2(2J)\rceil+\lceil\log_2(2J(J+1))\rceil\big).}
\end{equation}
\end{lemma}
\begin{proof}
For a finite nonempty set of left vertices let $a_i,b_i$ count
left and right vertices in its closed $i$-neighbourhood. Suppose
$b_R<a_0$. Put $A_i=a_i-a_0$, $B_i=a_0-b_i$, $z_i=A_i-B_i$.
The outward flow $A_i+B_i$ is received by the next layer, so
\begin{equation}\label{eq:growth}
 \copyeq{z_(i+1)-z_i >= (A_i+B_i)/M, i<R}{
 z_{i+1}-z_i\ge(A_i+B_i)/M,\qquad i<R.}
\end{equation}
Put $s=B_d$ and $G=\max\{s,A_{2d}\}$. Assigning a vertex of the
other type within $d$ steps gives
\[
 \copyeq{s-B_i<=J A_(i+d) for d<=i<=R-d, A_(R-d)-A_(2d)<=J s}{
 s-B_i\le J A_{i+d}\quad(d\le i\le R-d),\qquad
 A_{R-d}-A_{2d}\le J s .}
\]
For the first count, right vertices beyond $d$ must use new left
vertices. For the second, left vertices beyond $2d$ use right vertices
beyond $d$, of which there are at most $s$ up to radius $R$.

At $h=2d+2M$ we have $A_h\ge G/(2J)$. This follows directly if
$G=A_{2d}$, or from the first count if $G=s$ and $B_{d+2M}\le s/2$.
Otherwise summing \eqref{eq:growth} from $d$ for $2M$ steps gives a
rise of at least $s$, hence $A_{d+2M}-A_d\ge B_{d+2M}>s/2$.
From $h$ through $R-d$ the bounds are now
\[
 \copyeq{-G <= z_i <= (J+1)G, z_(i+1)-z_i >= max(|z_i|,G/(2J))/M}{
 -G\le z_i\le(J+1)G,\qquad
 z_{i+1}-z_i\ge\max\{|z_i|,G/(2J)\}/M .}
\]
While $z_i<0$ its negative part contracts by a factor at most
$1-1/M$, so it at least halves every $M$ steps. Thus
$M\lceil\log_2(2J)\rceil$ steps give $z_i\ge-G/(2J)$.
The next $2M$ steps give $z_i\ge G/(2J)$, after which it at least
doubles every $M$ steps since $(1+1/M)^M\ge2$. In another
$M(1+\lceil\log_2(2J(J+1))\rceil)$ steps it exceeds the upper bound,
within \eqref{eq:Rhall}. This proves Hall's condition. Reverse the
flow for the other side. The locally finite marriage theorem follows
by compactness for injections in each direction, followed by the
Schr\"oder--Bernstein argument along their alternating paths.
\end{proof}

If all $n$-balls have a common polynomial bound $P(n)$, choose $d$
with $(1+1/M)^d>P(d)$. A monochromatic $d$-ball is impossible,
since the flow out of each smaller ball, reversing signs if necessary,
forces growth by a factor of at least $1+1/M$. Use $J=\lceil P(d)\rceil$.
If the graph is a hyperfinite graphing with a measurable odd-degree
edge set, the matching can also be made measurable modulo null sets
at distance $3R$. Indeed in the bipartite graph joining opposite types
within $R$, a measurable perfect fractional matching exists by
Section~\ref{sec:transfer} and Lemma~\ref{lem:Hall}. Keep each selected
edge between opposite types. Replace a selected same-type edge $xy$
by $xz,zy$ through a measurably chosen point of the other type within
$d$ of $x$. Both new distances are at most $d+1$. Adding modulo two
preserves degree parity. Apply Theorem~\ref{thm:odd}.

\begin{proof}[Proof of Theorem~\ref{thm:copies}]
Given the left side of \eqref{eq:parity}, project back to $A\sqcup B$,
keeping the two types distinct even at an overlap. Undo the translations
on $C$ and project each of its copies to its original type in the same
way on both sides. Each matched pair gives unit flow from source to
target. Drop loops and take net values, obtaining a measurable
integer flow of divergence $k$ and $-k$ and uniformly bounded total
incident absolute value. The finitely many displacements after
projection give polynomial growth. With $b$ such displacements an
$n$-ball has at most $2(2n+1)^b$ vertices, by counting the signed
sums and the final type. Divide the flow by $k$. Lemma~\ref{lem:Hall}
yields $A\sim_{\rm a} B$ at all points, with only finitely many
possible sums of displacements.

For odd $k$, reduce the undivided flow modulo two. The preceding
measurable argument applies by hyperfiniteness for translations.
Restore the null set by the all-point matching just obtained.
This gives $A\sim_{\rm m} B$.

Conversely a measurable solution can be repeated, fixing $C$.
An arbitrary solution yields an extreme measurable fractional matching
on its graph of possible moves by Section~\ref{sec:transfer}. Two
copies then suffice measurably. Double the weights and assign the
two incidences at each vertex to its two copies in label order,
pairing equal edge occurrences at the two ends. This gives a
measurable perfect matching on a conull set, and the original
bijection doubled on the saturated exception completes it. Repeat
in pairs for even $k$.
\end{proof}

For the examples in Theorem~\ref{thm:directions}(ii), with all
translations allowed, exactly the even values of $k$ work in
\eqref{eq:parity}. The support restriction on $C$ is part of the
statement. The proof specifies where its copies must be projected.

\section{Where the obstruction is supported}\label{sec:classes}

We give a formulation using functions on one fixed bounded measurable
set $U\subset\R^p$. It explains why adjoining one arbitrarily short interval to both
sets can succeed when adjoining any finite number of common copies
of the original sets fails.

For $R=\Z,\R$ or $\Z/2\Z$ take bounded measurable $R$-valued functions
modulo equality almost everywhere, extended by zero off $U$. For a
translation subgroup $\Lambda$ put $\tau_t h(x)=h(x-t)$ and
\begin{equation}\label{eq:quotient}
 \copyeq{Q_R(U)=L^infinity(U;R)/D_R(U), D_R(U)={finite sums h-tau_t h : t in Lambda, h supported a.e. on U intersect (U-t)}}{
 \begin{aligned}
 Q_R(U)&=L^\infty(U;R)/D_R(U),\\
 D_R(U)&=\Big\{\sum_{i=1}^b(h_i-\tau_{t_i}h_i):
 \ t_i\in\Lambda,\quad h_i=0\ \text{a.e.\ off }U\cap(U-t_i)\Big\}.
 \end{aligned}}
\end{equation}
This is an algebraic quotient. The sums are finite and both ends
of each transfer must be in $U$. Write $[f]_R$ for the class of $f$.

\begin{theorem}\label{thm:torsion}
The kernel of the coefficient map $\copyeq{Q_Z(U) -> Q_R(U)}{Q_{\Z}(U)\to Q_{\R}(U)}$ is
exactly the torsion subgroup, and is annihilated by two. Reduction
modulo two is injective on this subgroup. For $\copyeq{U=A union B}{U=A\cup B}$ and
$\copyeq{f=1_A-1_B}{f=1_A-1_B}$ we have the following tests, where
$\sim_{\rm a}$ and $\sim_{\rm m}$ in \eqref{eq:twotests} alone
allow removal of null sets on both sides.
\begin{equation}\label{eq:twotests}
 \copyeq{modulo null sets: [1_A-1_B]_R=0 iff arbitrary equidecomposition, [1_A-1_B]_Z=0 iff measurable equidecomposition, by Lambda}{
 [f]_{\R}=0\ \Longleftrightarrow\ A\sim_{\rm a} B,\qquad
 [f]_{\Z}=0\ \Longleftrightarrow\ A\sim_{\rm m} B.}
\end{equation}
In every dimension there exists a compact nowhere dense $U$ of
positive volume for which the torsion subgroup has dimension
$2^{\aleph_0}$ over the two-element field, simultaneously for all
$\Lambda$ containing one fixed group generated by four axial translations.
With all translations allowed, the torsion subgroup vanishes whenever
$U$ has interior.
\end{theorem}

\begin{proof}
For null $U$ the quotients are zero and the tests modulo null sets
are immediate. Otherwise suppose an integer-valued $f$ has a
representation in $D_\R(U)$.
Reverse the negative transfers, obtaining nonnegative weights with
outgoing and incoming sums $s(x),a(x)$ and $s-a=f$. Choose an integer
$N>1+\|s\|_\infty+\|a\|_\infty$. Add weight $N-a(x)$ at $(x,x)$.
The new row and column sums are $N+f(x)$ and $N$. Make these the
numbers of left copies at $x$ and right copies at $x$, respectively.
Divide each weight equally among all the corresponding pairs of
copies. For a transfer of weight $w$ from $x$ to $y$, each copy
pair thus receives $w/((N+f(x))N)$. Summing over the target copies
gives $w/(N+f(x))$ per source copy, and summing over the source
copies gives $w/N$ per target copy. Hence the resulting hyperfinite
graphing has a measurable perfect fractional matching. Taking an extreme one and doubling gives an
integer flow with divergence $2f$ on projection to $U$, whence
$2[f]_{\Z}=0$. Conversely real coefficients kill torsion.
Reduction modulo two has kernel $2Q_{\Z}(U)$, by lifting each transfer
with coefficients zero or one. A torsion class $2y$ has $4y=0$, hence
$2y=0$, proving injectivity on torsion.

For \eqref{eq:twotests}, a measurable bijection itself gives an
integer representation by using the piece indicators. An arbitrary
bijection gives a measurable fractional matching by
Section~\ref{sec:transfer}, hence a real representation. In this
application the finitely many moves preserve the saturation of
the discarded null sets, so the graphing argument also applies to
a bijection defined only modulo null sets. Conversely,
lift the transfers to the two types $A\sqcup B$, assigning both
incoming and outgoing transfers at overlap points to the left copy
and sending one more unit there from left to right at zero displacement.
The divergence is now one on the left and minus one on the right.
Discard all exceptional null sets and their saturations under the
finitely generated group in the representation. The distance
argument of Section~\ref{sec:law} applies, with an integer upper
bound on the incident absolute sums. For integer transfers we also
have odd degrees by reduction modulo two. This proves both tests.

Use now the lag-four pair of Section~\ref{sec:isolate} before
compression, with $U=A\cup B$. Partition the stage indices into
infinite sets $I_j$, $j\ge1$. For a binary sequence $\alpha$ take
the union $E_\alpha$ of all layers, on both sides, at stages in
$I_j$ with $\alpha_j=1$. Put
\[
 \copyeq{f_alpha=1_(E_alpha)(1_A-1_B), alpha in (Z/2Z)^N}{
 f_\alpha=1_{E_\alpha}(1_A-1_B),\qquad
 \alpha\in(\Z/2\Z)^{\N}.}
\]
The original all-point bijection respects every layer, using one
finite list in $\Gamma_0 e$. Thus $[f_\alpha]_\R=0$ for all the
groups in the assertion. The same applies to intersections of two
stage selections, so their doubled differences vanish in the integer
quotient. Hence $\alpha\mapsto[f_\alpha]_\Z$ is additive.

If $\alpha\ne0$ and an integer representation existed, use all
its displacements and their negatives in Section~\ref{sec:isolate}.
At every sufficiently late selected stage a layer is isolated with
respect to these transfers. On that layer the divergence is exactly
$1_A-1_B$ almost everywhere. Apply the integer test of
\eqref{eq:twotests} on this layer, using only the finitely generated
group of the transfers. The fact that new displacements are words in the old ones would
not by itself ensure locality for a displacement acting directly.
Use the graph on the tagged layer consisting only of the lifted
transfer edges and the overlap edges. The matching produced
by Section~\ref{sec:law} uses paths of bounded length in this very graph.
On the selected layer each step stays on a transverse slice and
projects within distance four in the subdivided path by
Section~\ref{sec:tags}. The projected matching has bounded distance,
contrary to Lemma~\ref{lem:digits} on almost every slice. Here the
projection uses the same vertex or midpoint for both copies of a
common point. The exceptional points discarded in
Section~\ref{sec:tags} can be removed throughout these paths by
saturating under the countably many words in the transfer moves.

This embeds the full product $(\Z/2\Z)^{\N}$ in the torsion subgroup.
It has continuum many independent elements, by taking indicators of
the sets of finite prefixes of distinct infinite binary words in
one enumeration of the finite words. Pairwise intersections are finite.
There are at most continuum many classes since there are Borel
representatives.

Finally suppose $U$ has interior and all translations are allowed.
In the copy construction of the first paragraph there is at least
one left copy at every point of $U$. Project to a torus modulo a
cubic lattice so fine that an entire fundamental cube lies there.
Use this torus for $H$ in Lemma~\ref{lem:transfer}. Take $y_a$ to
be the projection and $P(z)$ all left copies above $z$. The
multiplicities are uniformly bounded and null sets are preserved in
both directions. Use as edges translations by the projected differences
of the original moves and their negatives, adjoining two translations
independent modulo the lattice. Every component is a Cayley graph
of a finitely generated abelian group of rank at least two, hence
one-ended. Indeed in basis coordinates the complement of a large
box in the free factor is connected, and a finite factor and a change
of finite generators preserve the ends by bounded path replacement.
All added edges lift to a finite list by boundedness. The lemma gives
a measurable matching modulo null sets. Projecting it back gives an
integer representation of $f$ itself.
\end{proof}

In particular, adjoining the same disjoint closed ball of any positive
radius to the two translation examples gives a measurable
equidecomposition with all translations allowed. The original
arbitrary equidecomposition, extended by the identity, gives the real
test and restores the exceptional null set. On the line an interval
of arbitrarily small positive length therefore suffices, whereas
finitely many translates of the compact nowhere dense inputs cannot
even cover such an interval.

\section{Finite calculations}\label{sec:calculations}

The accompanying programs use Python 3.10 or later and the standard
library. Each runs independently with assertions enabled, for
example \texttt{python rotations.py}. They require no input files
and stop if Python has disabled assertions. The calculations test
finite instances. The proofs above are independent of them.

\begin{itemize}
\item \texttt{rotations.py} implements the two transversals of
Section~\ref{sec:circle} on finite orbits. For all $872$ reduced ratios
in $(0,1)$ of odd denominator at most $65$, the $115\,568$ grid
inputs, including endpoints, have the required images. For all
$435$ reduced ratios of even denominator at most $64$ it checks
the two orbit imbalances and the half-open bijections on $56\,862$
inputs. For five rational sample graphs in Section~\ref{sec:torus} it tests $466\,560$
triples of normals and finds $1\,163\,330$ distinct slots at
$N=11\,000$.

\item \texttt{directions.py} checks $258$ homogeneous evaluation
minors from Section~\ref{sec:layers} in dimensions two through five
and degrees one through four. A further $2\,112$ determinants use
two slots per layer with shared transverse coordinates. For
$(p,k)=(3,2),(3,3),(4,2)$ it checks all $2^{D(p,k)}$ ways to take
one slot per layer. Reduction modulo $1\,000\,003$ certifies
nonvanishing after clearing denominators. It checks the quadratic
image count of Lemma~\ref{lem:arithmetic} at modulus $15\,015$
and the deletion bounds at $B=32,64,256,1024$, enclosing
$60\log B$ by rational bounds before rounding up.

\item \texttt{carries.py} generates the transition table of
Section~\ref{sec:carries} and checks all $35\,890$ sparse binary
patterns on seventeen entries. At lag six it checks that the
$438$ updates restore the state and that every one of the $184\,813$
nonzero states for moduli two through seven produces three
successive nonzero outputs within those updates. It also tests
the scale changes of Section~\ref{sec:sieve} on finite words with
reduced radices and switch spacings.

\item \texttt{incidence.py} keeps a pair of integer coordinates
for each formal expression $a+\theta b$ at lag six. On five finite
paths it checks the assignments of Section~\ref{sec:tags} in both
directions, with a target copy of the terminal vertex to account for
the extra vertex of a finite path. The tests cover $270\,484$ pairs.
For the $139$ pairs of positions coinciding after removal of the
tags, it checks the projected distance bound of four.

\item \texttt{columns.py} checks the separation estimates of
Lemma~\ref{lem:compress} on $2\,250$ inputs without spelling out the
long words. It then uses smaller bases to construct the paths for
$r=3,4,6,12$. On four sample assignments for each $r$ it checks the
allowed steps, the two copy counts in \eqref{eq:copies}, and the full
domain and range including unused paths.

\item \texttt{parity.py} tests $5\,340$ pairs of local direction
assignments in Section~\ref{sec:odd}. For all $26\,704$ connected
simple graphs on six labelled vertices with a fixed division into
two triples it checks the neighbourhood inequalities of
Lemma~\ref{lem:Hall}. It independently computes shortest distances
and minimizes the largest distance over all six bijections. The two
methods agree. The minimum is one, two and three in $15\,568$,
$10\,536$ and $600$ cases, respectively.
\end{itemize}

\end{document}